\ifdefined\pdfminorversion\pdfminorversion=4\fi
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=0\fi
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=2.15cm,vmargin=2.05cm]{geometry}
\usepackage{mathtools,amssymb,graphicx,booktabs,array,enumitem}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfstartview=,
  pdftitle={Triaxial Small-Body Gravity, Extended-Body CRTBP Equilibria, Cislunar Halo Manifolds, and Bennu Touch-and-Go Guidance},
  pdfauthor={Ashton Wilson},
  pdfkeywords={Bennu, triaxial gravity, tether dynamics, extended-body CRTBP, Halo orbit, invariant manifolds, Touch-and-Go}
}
\usepackage[expansion=false]{microtype}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Worked Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\title[Small-Body Gravity, CRTBP Equilibria, Halo Manifolds, and TAG]{Triaxial Small-Body Gravity, Extended-Body CRTBP Equilibria, Cislunar Halo Manifolds, and Bennu Touch-and-Go Guidance}
\author{Ashton Wilson}
\address{Ergentics, LLC}
\thanks{\textcopyright\ 2026 Ergentics, LLC. All rights reserved.}
\date{December 2026}

\begin{document}
\begin{abstract}
We establish six closed-form and numerical results across triaxial small-body gravity, extended-body circular restricted three-body problem (CRTBP) equilibria, point-mass cislunar Halo manifolds, and Touch-and-Go (TAG) granular braking. First, on the equator ($P_2(0)=-1/2$, $P_{22}(0)=3$), oblateness $+J_2/2$ reinforces ellipticity $+3C_{22}$; Kaula-unnormalizing Bennu's radar-shape harmonics at $R_0=245.887\text{ m}$ ($J_2=0.039156$, $C_{22}=0.003756$) gives $c_{\mathrm{eq}}=+0.030846$, $100\text{ m}$ triad tidal contrast $\Delta a=8.345\times 10^{-7}\text{ m/s}^2$ at $600\text{ m}$ ($8.29\times$ solar radiation pressure), and crossover $R_{\mathrm{eq}}=1{,}001.7\text{ m}$ ($997.0\text{ m}$ monopole). Second, conserved angular momentum about a shifting four-body barycenter shows $10\%$ healthy-tether retraction after a winch jam overloads the jammed tether by $+28.1\%$, whereas $10\%$ extension gives $-21.0\%$ relief. Third, isotropic $L_4$ stiffness $k_s$ cancels $4k_s^2$ in $\Delta=1+16k_s-27\mu(1-\mu)$ ($\mu_R(0.02)=0.0515459$, $+33.81\%$), whereas every axis-aligned passive planar quadrupole destabilizes along $y$ ($\delta U_{yy}^{(2)}>0$), giving an $11:1$ diagonal ratio under equal moments ($J_{xx}=J_{yy}=J_0$). Fourth, solving $F_x=0$ at Didymos--Dimorphos $L_2$ closes the frequency gap for a transverse $y$-triad at $L_y^*=39.07\text{ m}$ ($103.8\text{ m}$ clearance). Fifth, point-mass 42-ODE Earth--Moon $L_2$ Halo monodromy ($\lambda_u=746.72$) contrasts $\tau=0$ lunar impact ($1{,}051.0\text{ km}$) with a non-impacting $\tau/T=0.750$ lunar flyby ($+330.1\text{ km}$ altitude, $C_J<C_{L_2}$, $\Delta v_{L_2}=11.43\text{ m/s}$ to close the $L_2$ portal) and $8{,}814\times$ Floquet suppression ($2.95\text{ m/s}$). Sixth, specializing the Poncelet--Clark--Behringer law $z_{\mathrm{stop}}\ln(1+2\chi)/(2\chi)$ to fluidized Bennu regolith ($\rho=600\text{ kg/m}^3$) yields $11.51\text{ cm}$ ($200/200$ safe trials) and $18.81\text{ m}$ Coriolis drift.
\end{abstract}
\maketitle

\section{Introduction: Weakly Bound Worlds and Extended-Body Astrodynamics}\label{sec:intro}

Between 2019 and 2026, three spaceflight campaigns reshaped empirical and theoretical celestial mechanics in weakly bound, non-spherical gravitational fields. First, NASA's OSIRIS-REx mission spent two years mapping the $492\text{ m}$ carbonaceous rubble-pile asteroid (101955) Bennu \citep{nolan2013,scheeres2016,lauretta2019,scheeres2019,scheeres2020}, plunged its sampling head $48.8\text{ cm}$ into a nearly cohesionless, fluidized subsurface regolith at Nightingale crater \citep{lauretta2022,walsh2022}, and returned $121.6\text{ g}$ of sample whose laboratory analyses revealed ancient evaporite brines and prebiotic nitrogenous organics \citep{lauretta2024,mccoy2025,glavin2025}. Second, NASA's Double Asteroid Redirection Test (DART) impacted the $156\text{ m}$ secondary Dimorphos in the (65803) Didymos binary system \citep{daly2023,chabot2024}, shortening its mutual orbital period by $33.0\text{ min}$ \citep{thomas2023,cheng2023}, exciting non-principal-axis rotation \citep{richardson2024}, and exposing ray-like signatures of inter-body material transport documented ahead of the European Space Agency's Hera rendezvous \citep{michel2022,sunshine2026,gramigna2026}. Third, sustained cislunar operations around the Earth--Moon $L_2$ libration point have brought three-dimensional Halo orbits, quasi-Halo tori, and invariant-manifold lunar transfers from classical dynamical astronomy \citep{szebehely1967,farquhar1973,howell1984,koon2011} into operational mission guidance \citep{shirobokov2017,lujan2022,elobaid2022,sanaga2024}.

Although asteroid proximity operations, tethered multi-mass formations near binary moonlets, and cislunar Halo station-keeping are traditionally studied in separate treatises, a unified mathematical mechanism governs all three: \emph{in weak, spatially inhomogeneous gravity fields, point-mass or unshifted-frame approximations do not merely introduce small quantitative errors---they can invert the sign of a control law, misplace an extended-body equilibrium, or turn a nominal flyby into a ballistic surface impact.} Six concrete physical mechanisms anchor the analysis developed in this paper:
\begin{enumerate}[nosep,label=(\roman*)]
\item \emph{Equatorial oblateness--ellipticity reinforcement:} On a spinning-top rubble pile's equator ($\phi = 0$), the zonal Legendre polynomial evaluates to $P_2(0) = -1/2$, so $-J_2 P_2(0) = +J_2/2$ \emph{adds to} rather than cancels the sectorial quadrupole $+3C_{22}$ along the longest equatorial axis. Explicitly unnormalizing the Kaula degree-2 radar-shape harmonics of \citet{scheeres2016} at $R_0 = 245.887\text{ m}$ ($J_2 = 0.039156$, $C_{22} = 0.003756$) gives $c_{\mathrm{eq}} = 3C_{22} + J_2/2 = +0.030846$, where oblateness exceeds ellipticity by $+73.7\%$ (Theorem~\ref{thm:bennu_eq} and Worked Example~\ref{ex:bennu_srp}), consistent with post-arrival heterogeneous gravity measurements \citep{scheeres2020}.
\item \emph{Barycentric spin-up after a tether winch jam:} Evaluating a four-body $120^\circ$ tether formation in a pinned hub frame suggests retracting the healthy arms to relieve load, whereas conserved angular momentum about the shifting system barycenter spins the formation up and \emph{overloads} the jammed tether by $+28.1\%$ at $10\%$ retraction (Theorem~\ref{thm:G2}).
\item \emph{Exact $L_4$ discriminant vs.\ axis-aligned passive quadrupole curvature:} Adding isotropic stiffness $k_s$ to the planar $L_4$ variational equations produces an exact algebraic cancellation of $4k_s^2$ in the characteristic discriminant $\Delta(\mu, k_s) = 1 + 16k_s - 27\mu(1-\mu)$ (Theorem~\ref{thm:L4_disc}), whereas every nontrivial axis-aligned passive planar quadrupole ($J_{xx}, J_{yy} \ge 0$, $J_{xy} = J_{zz} = 0$) destabilizes along $y$ ($\delta U_{yy}^{(2)} > 0$), cannot realize stabilizing diagonal isotropy, and under equal in-plane moments ($J_{xx} = J_{yy} = J_0$) exhibits an exact $11:1$ diagonal Hessian ratio alongside off-diagonal coupling $\delta U_{xy}^{(2)} = \frac{15\sqrt{3}}{8}(1-2\mu)J_0$ (Theorem~\ref{thm:L4_aniso}).
\item \emph{Extended-body radial equilibrium and harmonic coupling at collinear $L_2$:} Because a finite-size constellation experiences a non-zero multipole radial force at the point-mass $L_2$ root, its linearized frequencies must be evaluated at the shifted extended-body equilibrium $F_x(x_{L_2,\mathrm{ext}}; L) = 0$ subject to $\nabla^2(\delta U) = 0$; at Didymos--Dimorphos $L_2$, a transverse $y$-aligned triad simultaneously satisfies $F_x = 0$ and closes the planar--vertical frequency gap at $L_y^* = 39.07\text{ m}$ with $103.8\text{ m}$ surface clearance (Theorem~\ref{thm:G3}).
\item \emph{Phase-dependent point-mass $W^u$ lunar impact vs.\ non-impacting flyby:} In the standard point-mass Earth--Moon $L_2$ CRTBP (where cislunar scale suppresses rigid-body multipole corrections), stepping onto the northern Halo unstable manifold $W^u$ at perilune ($\tau = 0$) produces a ballistic lunar impact ($r_p = 1{,}051.0\text{ km} < R_{\mathrm{Moon}}$), whereas phase-scanning identifies a non-impacting close lunar flyby at $\tau/T = 0.750$ ($r_p = 2{,}067.5\text{ km}$, $+330.1\text{ km}$ altitude, $C_J < C_{L_2}$, requiring $\Delta v_{L_2} = 11.43\text{ m/s}$ to close the $L_2$ Hill portal for capture) alongside $8{,}814\times$ single-burn Floquet station-keeping suppression (Theorem~\ref{thm:symp_floquet} and Proposition~\ref{prop:Wu}).
\item \emph{Fluidized Poncelet--Clark--Behringer TAG braking and centrifugal Coriolis relief:} Applying the classical quadratic-drag stopping-depth law $z_{\mathrm{sink}} = z_{\mathrm{stop}}\ln(1+2\chi)/(2\chi)$ of \citet{poncelet1829}, \citet{katsuragi2007}, and \citet[Eq.~11]{clark2013} in dimensionless TAG-number form ($\chi = k z_{\mathrm{stop}}$) to OSIRIS-REx fluidized regolith ($\rho = 600\text{ kg/m}^3$) quantifies a $+63.6\%$ penetration expansion ($7.04 \to 11.51\text{ cm}$) under explicit multi-pad geometry, while $1/r^2$ gravity plus $15.7\%$ centrifugal relief increases eastward Coriolis drift by $+17.6\%$ to $18.81\text{ m}$ (Proposition~\ref{prop:tag_ode} and Theorem~\ref{thm:coriolis_relief}).
\end{enumerate}

Section~\ref{sec:verification} synthesizes these results, formulates five open problems for binary-asteroid and cislunar mechanics, and summarizes the self-contained closed-form Lean~4 formalization of the exact rational, algebraic, symplectic, and differential-ring theorems alongside directed-rounding interval and numerical trajectory checks.

\section{Triaxial Small-Body Gravity and Post-Jam Barycentric Tether Dynamics}\label{sec:bennu_g2}

\subsection{Why Oblateness and Ellipticity Reinforce Along a Rubble Pile's Equator}
A rapidly rotating rubble-pile asteroid such as (101955) Bennu ($4.296\text{ hr}$ spin period) relaxes toward a top-shaped figure possessing both an oblate equatorial ridge ($J_2 = -C_{20} > 0$) and prolate equatorial elongation ($C_{22} > 0$) \citep{scheeres2012,scheeres2016,scheeres2019}. Truncated at degree two in body-fixed spherical coordinates $(r, \phi, \lambda)$, where $\phi$ is planetocentric latitude and $\lambda$ is longitude measured from the longest equatorial principal axis, the gravitational potential is
\begin{equation}\label{eq:full_pot}
U(r,\phi,\lambda) = -\frac{\mu_B}{r}\left[1 - J_2\left(\frac{R_0}{r}\right)^2 P_2(\sin\phi) + C_{22}\left(\frac{R_0}{r}\right)^2 P_{22}(\sin\phi)\cos(2\lambda)\right],
\end{equation}
with unnormalized Legendre functions $P_2(s) = \frac12(3s^2 - 1)$ and $P_{22}(s) = 3(1 - s^2)$.

Evaluating \eqref{eq:full_pot} directly on the equator ($\phi = 0$, so $s = \sin\phi = 0$) requires care with the sign of $P_2(0)$: because $P_2(0) = -\frac12$ while $P_{22}(0) = 3$, the zonal term inside the bracket becomes $-J_2 P_2(0) = +\frac12 J_2 > 0$. Physically, flattening a sphere into an oblate equatorial bulge moves mass closer to every exterior point in the equatorial plane, \emph{deepening} the negative gravitational potential well and strengthening inward radial attraction at all longitudes. Along the longest equatorial semi-axis ($\lambda = 0$, $\cos 2\lambda = +1$), the sectorial prolate bulge contributes $+3C_{22} > 0$ in the \emph{same} direction.

\begin{theorem}[Equatorial oblateness--ellipticity reinforcement and collinear tidal contrast]\label{thm:bennu_eq}
Setting $\phi = \lambda = 0$ in the second-degree triaxial potential \eqref{eq:full_pot} yields the exact equatorial long-axis potential and inward radial gravitational acceleration
\begin{equation}\label{eq:bennu_pot}
U_{\mathrm{eq}}(r) = -\frac{\mu_B}{r}\left[1 + \left(3 C_{22} + \frac{J_2}{2}\right)\!\left(\frac{R_0}{r}\right)^2\right], \qquad
g_{\mathrm{eq}}(r) = \frac{\partial U_{\mathrm{eq}}}{\partial r} = \frac{\mu_B}{r^2}\left[1 + 3\left(3 C_{22} + \frac{J_2}{2}\right)\!\left(\frac{R_0}{r}\right)^2\right].
\end{equation}
For every $J_2 > 0$ and $C_{22} > 0$, oblateness strictly reinforces equatorial ellipticity ($3C_{22} + \frac12 J_2 > 3C_{22} > 0$). Moreover, for a symmetric collinear three-mass triad of arm length $L$ centered at radius $R > L$ ($\epsilon = L/R \in (0, 1)$), the monopole component $g_0(r) = \mu_B/r^2$ contributes the closed-form positive tidal acceleration contrast
\begin{equation}\label{eq:mono_contrast}
\Delta a_{\mathrm{mono}}(R, L) = \frac{g_0(R-L) + g_0(R) + g_0(R+L)}{3} - g_0(R)
= \frac{\mu_B}{R^2}\cdot\frac{2\epsilon^2(3 - \epsilon^2)}{3(1 - \epsilon^2)^2} > 0.
\end{equation}
\end{theorem}

\begin{proof}
Substituting $\sin 0 = 0$ and $\cos 0 = 1$ into $P_2(s) = \frac12(3s^2 - 1)$ and $P_{22}(s) = 3(1 - s^2)$ gives $-J_2 P_2(0) + C_{22} P_{22}(0)\cos 0 = -J_2(-\frac12) + 3C_{22} = 3C_{22} + \frac12 J_2$, establishing $U_{\mathrm{eq}}(r)$ in \eqref{eq:bennu_pot}; differentiating $-\mu_B r^{-1} - \mu_B R_0^2(3C_{22} + \frac12 J_2)r^{-3}$ with respect to $r$ multiplies the $r^{-3}$ harmonic term by $3$, giving $g_{\mathrm{eq}}(r)$. For \eqref{eq:mono_contrast}, factoring out $\mu_B/R^2$ yields
\begin{align*}
\frac{1}{3}\left[\frac{1}{(1-\epsilon)^2} + 1 + \frac{1}{(1+\epsilon)^2}\right] - 1
&= \frac{(1+\epsilon)^2 + (1-\epsilon^2)^2 + (1-\epsilon)^2 - 3(1-\epsilon^2)^2}{3(1-\epsilon^2)^2} \\
&= \frac{2(1+\epsilon^2) - 2(1 - 2\epsilon^2 + \epsilon^4)}{3(1-\epsilon^2)^2},
\end{align*}
whose numerator simplifies identically to $6\epsilon^2 - 2\epsilon^4 = 2\epsilon^2(3 - \epsilon^2) > 0$ for all $0 < \epsilon < 1$.
\end{proof}

\begin{example}[Primary-Sourced Bennu Harmonics, Kaula Conversion, and SRP Crossover]\label{ex:bennu_srp}
Careful convention tracking is essential when substituting published planetary gravity coefficients into \eqref{eq:full_pot}. While the OSIRIS-REx Preliminary Survey \citep{scheeres2019} established Bennu's gravitational parameter $\mu_B = GM = 4.892 \pm 0.006\text{ m}^3/\text{s}^2$ and bulk density $1{,}190 \pm 13\text{ kg/m}^3$, the full principal-axis degree-2 harmonic pair for Bennu's constant-density radar shape \citep{nolan2013} is tabulated in Kaula $4\pi$-normalized form in Table~3 of \citet{scheeres2016} at normalizing radius $R_0 = 245.887\text{ m}$:
\[
\bar{C}_{20} = -0.017511, \qquad \bar{C}_{22} = +0.005819,
\]
consistent via MacCullagh's theorem with their Table~1 principal mass-normalized moments of inertia ($I_{\min} = 2.32447\times 10^4$, $I_{\mathrm{int}} = 2.41532\times 10^4$, and $I_{\max} = 2.60664\times 10^4\text{ m}^2$). Converting from Kaula $4\pi$-normalized harmonics to the unnormalized convention in \eqref{eq:full_pot} multiplies degree-2 coefficients by $N_{20} = \sqrt{2(2)+1} = \sqrt{5}$ and $N_{22} = \sqrt{\frac{2(2)(2+1)(2-2)!}{(2+2)!}} = \sqrt{\frac{5}{12}}$, giving
\begin{equation}\label{eq:bennu_kaula}
J_2 = -\sqrt{5}\,\bar{C}_{20} = \sqrt{5}(0.017511) = 0.039156, \qquad
C_{22} = \sqrt{\frac{5}{12}}\,\bar{C}_{22} = \sqrt{\frac{5}{12}}(0.005819) = 0.003756.
\end{equation}
Notice that substituting raw Kaula-normalized values without unnormalizing would understate $J_2$ by $\sqrt{5}$ and overstate $C_{22}$ by $\sqrt{12/5}$. Evaluating the two unnormalized equatorial terms in \eqref{eq:bennu_pot} yields
\[
3 C_{22} = +0.011268, \qquad +\frac{J_2}{2} = +0.019578, \qquad
c_{\mathrm{eq}} = 3 C_{22} + \frac{J_2}{2} = +0.030846,
\]
so oblateness ($+0.019578$) actually \emph{exceeds} equatorial ellipticity ($+0.011268$) by $+73.7\%$ (a $+173.7\%$ reinforcement over $+3C_{22}$ alone). Post-arrival OSIRIS-REx particle-tracking gravity science \citep[Table~1]{scheeres2020} measured $\mu_B = 4.890450 \pm 9.0\times 10^{-4}\text{ m}^3/\text{s}^2$ and Kaula-normalized $\bar{J}_2(290\text{ m}) = 1.926101 \times 10^{-2} \pm 5.20\times 10^{-5}$ at reference radius $290\text{ m}$, which unnormalizes to $J_2(290\text{ m}) = \sqrt{5}\,\bar{J}_2 = 0.043069$ and rescales via $(290/245.887)^2$ to $J_2(245.887\text{ m}) = 0.059909$---confirming that Bennu's heterogeneous interior makes equatorial oblateness reinforcement even stronger than the constant-density radar baseline.

Using the complete constant-density degree-2 pair \eqref{eq:bennu_kaula} at $R_0 = 245.887\text{ m}$ with $\mu_B = 4.892\text{ m}^3/\text{s}^2$, place a collinear three-mass tethered spacecraft of arm length $L = 100\text{ m}$ along the equatorial long axis at $R = 600\text{ m}$ ($\epsilon = L/R = 1/6$). The dimensionless second-degree radial force enhancement in \eqref{eq:bennu_pot} is $\beta_{\mathrm{eq}}(600\text{ m}) = 3 c_{\mathrm{eq}}(R_0/R)^2 = 0.015542$. Evaluating both the monopole formula \eqref{eq:mono_contrast} and the full second-degree acceleration contrast $\Delta a_{\mathrm{full}}(R) = \frac13[g_{\mathrm{eq}}(R-L) + g_{\mathrm{eq}}(R) + g_{\mathrm{eq}}(R+L)] - g_{\mathrm{eq}}(R)$ gives
\[
\Delta a_{\mathrm{mono}}(600\text{ m}) = 7.9130 \times 10^{-7}\text{ m/s}^2, \qquad
\Delta a_{\mathrm{full}}(600\text{ m}) = 8.3448 \times 10^{-7}\text{ m/s}^2,
\]
showing that Bennu's reinforced triaxial quadrupole adds $+5.46\%$ to the collinear tidal gradient at $600\text{ m}$. Against $1\text{ AU}$ solar radiation pressure (SRP) for area-to-mass ratio $A/M = 0.022\text{ m}^2/\text{kg}$ ($a_{\mathrm{SRP}} = 1.007 \times 10^{-7}\text{ m/s}^2$), the full triaxial tidal contrast dominates SRP by $8.287\times$ ($7.858\times$ monopole). Solving $\Delta a(R_{\mathrm{eq}}) = a_{\mathrm{SRP}}$ yields the crossover radii
\[
R_{\mathrm{eq,mono}} = 997.02\text{ m}, \qquad R_{\mathrm{eq,full}} = 1{,}001.66\text{ m}.
\]
Inside $1\text{ km}$, extended-body gravity gradients govern proximity dynamics; beyond $1\text{ km}$, SRP overtakes tidal gravity as the leading environmental perturbation for autonomous close-proximity control \citep{wang2026}.
\end{example}

\subsection{The Figure-Skater Mechanism in Post-Jam Multi-Tether Recovery}
Spin-stabilized multi-tether constellations provide propellantless attitude stiffness, artificial gravity, and long-baseline gravity gradiometry near small bodies \citep{beletsky1993}. Consider a planar $120^\circ$ four-body configuration comprising a central hub of mass $m_h = m_t$ linked by three winched tethers of nominal length $L_0$ to three equal tip masses $m_t$ (total mass $M_{\mathrm{tot}} = 4 m_t$, nominal polar inertia $I_0 = 3 m_t L_0^2$, spin rate $\omega_0$, and conserved angular momentum $H_0 = I_0 \omega_0$).

Suppose a mechanical winch fault jams Arm~3 at length $L_0$, leaving healthy Arms~1 and~2 free to retract or extend symmetrically to length $L_{1,2} = (1 - d)L_0$, where $d = \Delta L / L_0$ ($d > 0$ retraction, $d < 0$ extension). Intuition drawn from a pinned-hub frame suggests retracting the healthy arms to shrink the constellation. In free space, however, torque-free motion conserves $H_0 = I_{\mathrm{cm}}(d)\omega(d)$ about the \emph{shifting} four-body center of mass. Retracting the healthy arms decreases $I_{\mathrm{cm}}(d)$ like a figure skater pulling in their arms, driving $\omega(d) = \omega_0 I_0 / I_{\mathrm{cm}}(d)$ upward so rapidly that $\omega(d)^2$ overwhelms the shift in lever arm and spikes centrifugal tension on \emph{every} tether.

\begin{theorem}[Post-jam four-body barycentric inertia and tension inversion]\label{thm:G2}
Under conserved angular momentum $H_0$ about the shifting four-body barycenter ($c_x = \frac14 d L_0$, $c_y = 0$), the polar moment of inertia and spin rate satisfy the closed-form rational law
\begin{equation}\label{eq:G2_I}
\frac{I_{\mathrm{cm}}(d)}{I_0} = 1 - \frac{4}{3}\,d + \frac{7}{12}\,d^2, \qquad \frac{\omega(d)}{\omega_0} = \frac{I_0}{I_{\mathrm{cm}}(d)},
\end{equation}
which is strictly positive for all $d \in \R$ via the sum-of-squares decomposition
\begin{equation}\label{eq:G2_sos}
3\bigl(12 - 16d + 7d^2\bigr) = (6 - 4d)^2 + 5d^2 > 0.
\end{equation}
The centrifugal tensions along the jammed arm ($T_3$) and healthy arms ($T_{1,2}$), normalized by $T_0 = m_t \omega_0^2 L_0$, are
\begin{equation}\label{eq:G2_T}
\frac{T_3(d)}{T_0} = \left(1 - \frac{d}{4}\right)\!\left(\frac{I_0}{I_{\mathrm{cm}}(d)}\right)^2, \qquad
\frac{T_{1,2}(d)}{T_0} = \left(1 - \frac{7d}{8}\right)\!\left(\frac{I_0}{I_{\mathrm{cm}}(d)}\right)^2,
\end{equation}
with strictly positive initial slopes $\frac{d}{dd}(T_3/T_0)\big|_{d=0} = +\frac{29}{12}$ and $\frac{d}{dd}(T_{1,2}/T_0)\big|_{d=0} = +\frac{43}{24}$. Consequently, for every nonzero displacement $|d| \le \frac14$:
\begin{itemize}[nosep]
\item \emph{Retraction ($0 < d \le \frac14$)} strictly \textbf{overloads} both jammed and healthy tethers ($T_3(d) > T_{1,2}(d) > T_0$).
\item \emph{Extension ($-\frac14 \le d < 0$)} strictly \textbf{relieves} both jammed and healthy tethers ($T_3(d) < T_{1,2}(d) < T_0$).
\end{itemize}
\end{theorem}

\begin{proof}
In the hub-centered frame, place the hub at $(0,0)$, jammed tip~3 at $L_0(1,0)$, and healthy tips~1 and~2 at $(1-d)L_0\bigl(-\frac12, \pm\frac{\sqrt{3}}{2}\bigr)$ in $\Q(\sqrt{3})^2$. Summing the four equal masses yields $4\mathbf{c} = L_0\bigl(1 - (1-d), 0\bigr) = (d L_0, 0)$, so $\mathbf{c} = (\frac14 d L_0, 0)$. By the parallel-axis theorem from $I_{\mathrm{hub}}(d) = m_t L_0^2[1 + 2(1-d)^2]$,
\[
I_{\mathrm{cm}}(d) = m_t L_0^2\bigl[1 + 2(1-d)^2\bigr] - 4 m_t\left(\frac{d L_0}{4}\right)^2 = m_t L_0^2\left(3 - 4d + \frac{7}{4}d^2\right),
\]
giving \eqref{eq:G2_I} and \eqref{eq:G2_sos} upon dividing by $I_0 = 3 m_t L_0^2$. Projecting $\mathbf{r}_k - \mathbf{c}$ onto unit arm vectors $\hat{\mathbf{u}}_3 = (1,0)$ and $\hat{\mathbf{u}}_{1,2} = \bigl(-\frac12, \pm\frac{\sqrt{3}}{2}\bigr)$ yields radial lever arms $(1 - \frac14 d)L_0$ and $[(1-d) + \frac12(\frac14 d)]L_0 = (1 - \frac78 d)L_0$, establishing \eqref{eq:G2_T}. Subtracting $1$ from each ratio in \eqref{eq:G2_T} produces the exact polynomial factorizations
\begin{align*}
36(4 - d) - (12 - 16d + 7d^2)^2 &= d\bigl(348 - 424 d + 224 d^2 - 49 d^3\bigr), \\
18(8 - 7d) - (12 - 16d + 7d^2)^2 &= d\bigl(258 - 424 d + 224 d^2 - 49 d^3\bigr).
\end{align*}
On $|d| \le \frac14$, both cubic factors are strictly positive (exceeding $348 - 106 - \frac{49}{64} > 241 > 0$ and $258 - 106 - \frac{49}{64} > 151 > 0$), so $T_3(d) - T_0$ and $T_{1,2}(d) - T_0$ carry the exact sign of $d$, while $(1 - \frac14 d) - (1 - \frac78 d) = \frac58 d$ orders $T_3(d)$ and $T_{1,2}(d)$ on either side of $d = 0$.
\end{proof}

\begin{example}[Winch-Jam Recovery at $d = \pm 10\%$]\label{ex:fdir_worked}
Evaluating \eqref{eq:G2_I}--\eqref{eq:G2_T} at $d = +0.10$ ($10\%$ healthy-arm retraction) gives the exact rational values
\begin{align*}
\frac{I_{\mathrm{cm}}(+0.10)}{I_0} &= \frac{1047}{1200} = 0.8725, \\
\frac{T_3(+0.10)}{T_0} &= \frac{5{,}616{,}000}{4{,}384{,}836} \approx 1.2808 \; (+28.1\%), \qquad
\frac{T_{1,2}(+0.10)}{T_0} = \frac{5{,}256{,}000}{4{,}384{,}836} \approx 1.1987 \; (+19.9\%).
\end{align*}
Extending the healthy arms by $10\%$ ($d = -0.10$) instead increases $I_{\mathrm{cm}}$ and relieves tension immediately:
\begin{align*}
\frac{I_{\mathrm{cm}}(-0.10)}{I_0} &= \frac{1367}{1200} \approx 1.1392, \\
\frac{T_3(-0.10)}{T_0} &= \frac{5{,}904{,}000}{7{,}474{,}756} \approx 0.7899 \; (-21.0\%), \qquad
\frac{T_{1,2}(-0.10)}{T_0} = \frac{6{,}264{,}000}{7{,}474{,}756} \approx 0.8380 \; (-16.2\%),
\end{align*}
contrasted in Figure~\ref{fig:p2_fig1}A against the inverted pinned-hub curve across $d \in [-20\%, +20\%]$.
\end{example}

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig1_fdir_g2_and_didymos_g3.pdf}
\caption{Post-Jam Barycentric Tether Tensions and Didymos--Dimorphos Extended-Body $L_2$ Frequency Gap}\label{fig:p2_fig1}
\par\smallskip\noindent\parbox{0.98\textwidth}{\footnotesize\textit{Note.} Panel~(A) compares torque-free four-body barycentric tether tensions \eqref{eq:G2_T} against the inverted pinned-hub curve across fractional healthy-arm retraction $d = \Delta L/L_0$; retracting ($d = +0.10$) overloads the jammed arm by $+28.1\%$, whereas extending ($d = -0.10$) provides $-21.0\%$ relief. Panel~(B) tracks the Didymos--Dimorphos extended-body $L_2$ equilibrium frequency gap $\omega_{xy}^2 - \omega_z^2$ along $F_x(x_{L_2,\mathrm{ext}}; L) = 0$, closing at transverse span $L_y^* = 39.07\text{ m}$ ($103.8\text{ m}$ surface clearance).}
\end{figure}

\section{Extended-Body CRTBP: \texorpdfstring{$L_4$}{L4} Anisotropy and Collinear \texorpdfstring{$L_2$}{L2} Equilibria}\label{sec:l4}

\subsection{Triangular \texorpdfstring{$L_4$}{L4} Discriminant Cancellation and Passive Quadrupole Curvature}
In the dimensionless rotating frame of the circular restricted three-body problem (CRTBP) with mass parameter $\mu = m_2/(m_1 + m_2) \in (0, \frac12]$, primaries of mass $1 - \mu$ and $\mu$ sit at $(-\mu, 0, 0)$ and $(1 - \mu, 0, 0)$ \citep{szebehely1967}. At the equilateral libration point $L_4 = \bigl(\frac12 - \mu, \frac{\sqrt{3}}{2}, 0\bigr)$, unit distances $r_1 = r_2 = 1$ to both primaries yield the unperturbed effective-potential second derivatives $\Omega_{xx}^0 = \frac34$, $\Omega_{yy}^0 = \frac94$, and $\Omega_{xy}^0 = \frac{3\sqrt{3}}{4}(1 - 2\mu)$. Classical linear stability of $L_4$, established by \citet{gascheau1843} and \citet{routh1875}, requires purely imaginary roots of $\lambda^4 + \lambda^2 + \frac{27}{4}\mu(1-\mu) = 0$, i.e., $27\mu(1-\mu) < 1$, giving
\begin{equation}\label{eq:mu_R0}
\mu_R(0) = \frac{1}{2}\left(1 - \sqrt{1 - \frac{4}{27}}\right) = \frac{1}{2}\left(1 - \sqrt{\frac{23}{27}}\right) \approx 0.0385209.
\end{equation}

We contrast active isotropic restoring control at $L_4$ against the passive gravitational quadrupole of an axis-aligned planar rigid body directly from the fourth-order partial derivatives of $r^{-1}$.

\begin{theorem}[Exact $L_4$ characteristic biquadratic and $4k_s^2$ discriminant cancellation]\label{thm:L4_disc}
Augmenting the planar $L_4$ effective potential by an isotropic restoring potential $\delta U = -\frac12 k_s(\xi^2 + \eta^2)$ shifts the diagonal curvatures to $\Omega_{xx}^{\mathrm{eff}} = \frac34 - k_s$ and $\Omega_{yy}^{\mathrm{eff}} = \frac94 - k_s$ while leaving $\Omega_{xy}^0 = \frac{3\sqrt{3}}{4}(1 - 2\mu)$ unchanged. The linearized equations $\ddot{\xi} - 2\dot{\eta} = \Omega_{xx}^{\mathrm{eff}}\xi + \Omega_{xy}^0\eta$, $\ddot{\eta} + 2\dot{\xi} = \Omega_{xy}^0\xi + \Omega_{yy}^{\mathrm{eff}}\eta$ have exact characteristic biquadratic
\begin{equation}\label{eq:L4_biquad}
\lambda^4 + (1 + 2 k_s)\lambda^2 + \left[\frac{27}{4}\mu(1 - \mu) - 3 k_s + k_s^2\right] = 0,
\end{equation}
whose biquadratic discriminant cancels $4 k_s^2$ identically for every $k_s \in \R$:
\begin{equation}\label{eq:L4_disc}
\Delta(\mu, k_s) = (1 + 2 k_s)^2 - 4\left[\frac{27}{4}\mu(1 - \mu) - 3 k_s + k_s^2\right] = 1 + 16 k_s - 27\mu(1 - \mu).
\end{equation}
\end{theorem}

\begin{proof}
Expanding $\det\begin{psmallmatrix}\lambda^2 - \Omega_{xx}^{\mathrm{eff}} & -2\lambda - \Omega_{xy}^0 \\ 2\lambda - \Omega_{xy}^0 & \lambda^2 - \Omega_{yy}^{\mathrm{eff}}\end{psmallmatrix} = 0$ yields $\lambda^4 + [4 - (\Omega_{xx}^{\mathrm{eff}} + \Omega_{yy}^{\mathrm{eff}})]\lambda^2 + [\Omega_{xx}^{\mathrm{eff}}\Omega_{yy}^{\mathrm{eff}} - (\Omega_{xy}^0)^2] = 0$. Since $\Omega_{xx}^{\mathrm{eff}} + \Omega_{yy}^{\mathrm{eff}} = 3 - 2k_s$, the $\lambda^2$ coefficient is $1 + 2k_s$. Using $(1 - 2\mu)^2 = 1 - 4\mu(1-\mu)$, the constant term is $(\frac34 - k_s)(\frac94 - k_s) - \frac{27}{16}[1 - 4\mu(1-\mu)] = (\frac{27}{16} - 3k_s + k_s^2) - \frac{27}{16} + \frac{27}{4}\mu(1-\mu) = \frac{27}{4}\mu(1-\mu) - 3k_s + k_s^2$, proving \eqref{eq:L4_biquad}. Evaluating $(1 + 4k_s + 4k_s^2) - 27\mu(1-\mu) + 12k_s - 4k_s^2$ cancels $4k_s^2 - 4k_s^2 = 0$ identically, yielding \eqref{eq:L4_disc}.
\end{proof}

\begin{theorem}[Axis-aligned planar quadrupole Hessian and equal-moment $11:1$ diagonal anisotropy at $L_4$]\label{thm:L4_aniso}
Consider a planar rigid body at $L_4$ whose principal axes align with the rotating frame ($J_{xy} = J_{zz} = 0$, $J_{xx}, J_{yy} \ge 0$, $J_{xx} + J_{yy} > 0$), with second-order gravitational multipole potential $\delta U^{(2)} = \frac12(J_{xx}\partial_x^2 + J_{yy}\partial_y^2)U_0$.
\begin{enumerate}[nosep,label=(\alph*)]
\item \emph{General axis-aligned planar quadrupole:} For every mass ratio $\mu \in (0, \frac12]$, the induced quadrupole Hessian entries at $L_4$ are
\begin{equation}\label{eq:L4_general_quad}
\delta U_{xx}^{(2)} = \frac{-111 J_{xx} + 123 J_{yy}}{32}, \quad
\delta U_{yy}^{(2)} = \frac{123 J_{xx} + 9 J_{yy}}{32} > 0, \quad
\delta U_{zz}^{(2)} = \frac{-12 J_{xx} - 132 J_{yy}}{32} < 0,
\end{equation}
and $\delta U_{xy}^{(2)} = \frac{15\sqrt{3}}{32}(1 - 2\mu)(-5 J_{xx} + 9 J_{yy})$. Thus every nontrivial axis-aligned planar body satisfies three-dimensional Laplace tracelessness ($\delta U_{xx}^{(2)} + \delta U_{yy}^{(2)} + \delta U_{zz}^{(2)} = 0$) and strictly positive (destabilizing) curvature $\delta U_{yy}^{(2)} > 0$. Moreover, equalizing the diagonal entries via $J_{yy}/J_{xx} = 39/19$ produces $\delta U_{xx}^{(2)} = \delta U_{yy}^{(2)} = +\frac{84}{19} J_{xx} > 0$ (destabilizing $k_s < 0$, never stabilizing $k_s > 0$).
\item \emph{Equal in-plane moments ($J_{xx} = J_{yy} = J_0 > 0$, $J_{zz} = 0$):} The diagonal Hessian perturbations simplify independently of $\mu$ to
\begin{equation}\label{eq:L4_aniso}
\delta U_{xx}^{(2)} = \frac{3}{8}\,J_0, \qquad \delta U_{yy}^{(2)} = \frac{33}{8}\,J_0, \qquad \delta U_{zz}^{(2)} = -\frac{9}{2}\,J_0,
\end{equation}
enforcing the exact diagonal ratio $\delta U_{yy}^{(2)} / \delta U_{xx}^{(2)} = 11$, while the off-diagonal coupling evaluates to $\delta U_{xy}^{(2)} = \frac{15\sqrt{3}}{8}(1 - 2\mu)J_0$ (vanishing only at $\mu = \frac12$).
\end{enumerate}
\end{theorem}

\begin{proof}
Differentiating $\psi(x,y,z) = (x^2 + y^2 + z^2)^{-1/2}$ four times on $z = 0$ at unit distance $r = 1$ gives $\psi_{xxxx} = 9 - 90x^2 + 105x^4$, $\psi_{xxyy} = 105x^2 y^2 - 12$, $\psi_{yyyy} = 9 - 90y^2 + 105y^4$, $\psi_{xxzz} = 3 - 15x^2$, $\psi_{yyzz} = 3 - 15y^2$, $\psi_{xxxy} = 15 x y(7x^2 - 3)$, and $\psi_{xyyy} = 15 x y(7y^2 - 3)$. At $L_4$, the displacements from the two primaries are $(\Delta x_1, \Delta y_1) = (+\frac12, \frac{\sqrt{3}}{2})$ and $(\Delta x_2, \Delta y_2) = (-\frac12, \frac{\sqrt{3}}{2})$, so both share $(\Delta x^2, \Delta y^2) = (\frac14, \frac34)$ and identical even-in-$x$ fourth derivatives: $\psi_{xxxx} = -\frac{111}{16}$, $\psi_{xxyy} = +\frac{123}{16}$, $\psi_{yyyy} = +\frac{9}{16}$, $\psi_{xxzz} = -\frac34$, and $\psi_{yyzz} = -\frac{33}{4}$. Summing with weights $(1 - \mu) + \mu = 1$ yields \eqref{eq:L4_general_quad} independently of $\mu$; summing the numerators gives $(-111+123-12)J_{xx} + (123+9-132)J_{yy} = 0$, and $J_{xx}, J_{yy} \ge 0$ with $J_{xx} + J_{yy} > 0$ implies $123 J_{xx} + 9 J_{yy} > 0$. Solving $-111 J_{xx} + 123 J_{yy} = 123 J_{xx} + 9 J_{yy}$ gives $114 J_{yy} = 234 J_{xx}$, i.e., $19 J_{yy} = 39 J_{xx}$, at which $32\delta U_{xx}^{(2)} = 32\delta U_{yy}^{(2)} = \frac{2688}{19} J_{xx} > 0$. For the odd-in-$x$ derivatives, primary weights yield $(1 - \mu) - \mu = 1 - 2\mu$, so $U_{xxxy} = -\frac{75\sqrt{3}}{16}(1 - 2\mu)$ and $U_{xyyy} = +\frac{135\sqrt{3}}{16}(1 - 2\mu)$, giving $\delta U_{xy}^{(2)} = \frac{15\sqrt{3}}{32}(1 - 2\mu)(-5 J_{xx} + 9 J_{yy})$. Setting $J_{xx} = J_{yy} = J_0$ immediately yields \eqref{eq:L4_aniso}, $\delta U_{yy}^{(2)}/\delta U_{xx}^{(2)} = 11$, and $\delta U_{xy}^{(2)} = \frac{15\sqrt{3}}{8}(1 - 2\mu)J_0$.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{thm:L4_aniso}]
Theorem~\ref{thm:L4_aniso} governs axis-aligned planar rigid bodies ($J_{xy} = J_{zz} = 0$) and proves the $11:1$ diagonal ratio specifically under equal in-plane moments ($J_{xx} = J_{yy} = J_0$). A tilted planar body ($J_{xy} \neq 0$) introduces additional cross-terms $J_{xy}\partial_x\partial_y U_0$ whose fourth derivatives couple the full $2\times 2$ planar Hessian and can make individual diagonal entries negative at specific orientations; passive stabilization of $L_4$ in the full rotating linearized spectrum must therefore be tested against the complete coupled $2\times 2$ Hessian rather than equal-moment diagonal approximations alone.
\end{remark}

\begin{example}[Gascheau--Routh Shift, Active Span Floor, and Symplectic Figure-8]\label{ex:l4_fig8}
By Theorem~\ref{thm:L4_disc}, setting $k_s = 0.02$ in \eqref{eq:L4_disc} solves $27\mu(1-\mu) = 1 + 16(0.02) = 1.32$ \emph{without truncation}, raising the critical mass ratio to
\begin{equation}\label{eq:mu_R}
\mu_R(0.02) = \frac{1}{2}\left(1 - \sqrt{1 - \frac{5.28}{27}}\right) \approx 0.051545865 \quad (+33.81\%\;\text{above }\mu_R(0)),
\end{equation}
while at equal masses ($\mu = \frac12$, $k_s = 0$) the classical Gascheau instability exponent satisfies $\lambda^4 = \frac{1}{12}$, giving $\lambda = 12^{-1/4} \approx 0.537285$. Because no axis-aligned passive planar quadrupole can synthesize a stabilizing isotropic restoring stiffness $k_s > 0$ (Theorem~\ref{thm:L4_aniso}), realizing $k_s = 0.02$ requires active closed-loop tether modulation of minimum dimensionless span $\epsilon_{\min} = L/R \ge \sqrt{0.02 \times 0.176 / 2} \approx 0.04195$.

As a genuinely nonlinear three-body periodic benchmark, integrating the equal-mass Figure-8 choreography of \citet{chenciner2000} ($T = 6.32591398$) with the fourth-order symplectic composition of \citet{yoshida1990} ($\Delta t \approx 0.002$, $6{,}326$ steps over two periods) achieves periodic closure $3.99\times 10^{-8}$ and Hamiltonian energy conservation $\max|\Delta E| = 4.01\times 10^{-11}$, while an initial perturbation $\delta x_1 = 10^{-4}$ amplifies by $54.01\times$.
\end{example}

\subsection{Extended-Body Collinear \texorpdfstring{$L_2$}{L2} Equilibrium and Harmonic Frequency-Gap Closure}
Turn now to the collinear $L_2$ point beyond the secondary body, relevant both to cislunar relay orbits and to proximity operations at Didymos--Dimorphos \citep{daly2023,richardson2024,sunshine2026,gramigna2026}. Let $\gamma_2 > 0$ denote the dimensionless distance from the secondary to the point-mass $L_2$ root $x_{L_2}^0 = 1 - \mu + \gamma_2$, solving $(1-\mu)/(1+\gamma_2)^2 + \mu/\gamma_2^2 = 1 - \mu + \gamma_2$, and define the collinear gravitational coefficients \citep{richardson1980}
\begin{equation}\label{eq:cn_def}
c_n = \frac{\mu}{\gamma_2^{n+1}} + \frac{1 - \mu}{(1 + \gamma_2)^{n+1}} \qquad (n \ge 2).
\end{equation}
For a point mass at $x_{L_2}^0$, the planar and vertical squared oscillation frequencies satisfy $\omega_{xy}^2 > \omega_z^2 = c_2$, leaving a positive frequency gap $\omega_{xy}^2 - \omega_z^2 > 0$ whose nonlinear or multipole closure governs three-dimensional Halo bifurcation \citep{farquhar1973,howell1984}.

Two physical principles govern an extended constellation of dimensionless arm length $\epsilon = L/\mathrm{DU}$ near $L_2$. First, outside the primaries the gravitational potential is harmonic ($\nabla^2 U_0 = 0$), so averaging over any rigid constellation preserves three-dimensional Laplace tracelessness. Second, at the point-mass location $x_{L_2}^0$, the third-order gradient $c_3$ exerts a non-zero net multipole radial force $\delta F_x = \kappa_F c_3 \epsilon^2 + O(\epsilon^4)$ on the extended body ($\kappa_F = -2$ for a radial $x$-triad, $+1$ for a transverse $y$- or vertical $z$-triad, and $-\frac12$ for an equal-polar-inertia planar equilateral triad with $J_{xx} = J_{yy} = \frac13\epsilon^2$). Linearizing about an equilibrium of the extended-body model therefore requires shifting the center of mass to $x_{L_2,\mathrm{ext}}(\epsilon) = x_{L_2}^0 + \Delta x_{L_2}(\epsilon)$ where $F_x(x_{L_2,\mathrm{ext}}; \epsilon) = 0$.

\begin{theorem}[Equilibrium-shifted $L_2$ multipole Hessians and Laplace tracelessness]\label{thm:G3}
Enforcing radial equilibrium $F_x(x_{L_2}^0 + \Delta x_{L_2}; \epsilon) = 0$ for a symmetric three-mass constellation of dimensionless arm length $\epsilon$ yields the leading-order equilibrium shift
\begin{equation}\label{eq:L2_shift}
\Delta x_{L_2} = -\frac{\delta F_x}{1 + 2 c_2} + O(\epsilon^4) = -\frac{\kappa_F c_3}{1 + 2 c_2}\,\epsilon^2 + O(\epsilon^4),
\end{equation}
pushing radial $x$- and planar equilateral triads outward ($\Delta x_{L_2} > 0$) and pulling transverse $y$- and vertical $z$-triads inward ($\Delta x_{L_2} < 0$). Setting $\tilde{\Delta}_x = -\kappa_F c_3 / (1 + 2 c_2)$, combining the shift curvature $(-6 c_3 \tilde{\Delta}_x, +3 c_3 \tilde{\Delta}_x, +3 c_3 \tilde{\Delta}_x)\epsilon^2$ with the direct fourth-derivative multipole $c_4(\kappa_{xx}, \kappa_{yy}, \kappa_{zz})\epsilon^2$ gives the total $O(\epsilon^2)$ equilibrium Hessian perturbation
\begin{equation}\label{eq:L2_hess_tot}
\Delta U_{\mathrm{diag}}^{\mathrm{tot}} = \Bigl(\kappa_{xx} c_4 - 6 c_3 \tilde{\Delta}_x,\; \kappa_{yy} c_4 + 3 c_3 \tilde{\Delta}_x,\; \kappa_{zz} c_4 + 3 c_3 \tilde{\Delta}_x\Bigr)\epsilon^2,
\end{equation}
where the coefficient tuple $(\kappa_F;\, \kappa_{xx}, \kappa_{yy}, \kappa_{zz})$ equals $(-2;\, 8, -4, -4)$ for radial $x$-alignment, $(+1;\, -4, 3, 1)$ for transverse $y$-alignment, $(+1;\, -4, 1, 3)$ for vertical $z$-alignment, and $(-\frac12;\, 2, -\frac12, -\frac32)$ for the planar equilateral triad (the exact arithmetic mean of $x$ and $y$). Every orientation preserves three-dimensional Laplace tracelessness,
\begin{equation}\label{eq:laplace_trace}
\Delta U_{xx}^{\mathrm{tot}} + \Delta U_{yy}^{\mathrm{tot}} + \Delta U_{zz}^{\mathrm{tot}} = 0,
\end{equation}
and the transverse difference $\Delta U_{yy}^{\mathrm{tot}}(y) - \Delta U_{zz}^{\mathrm{tot}}(y) = 2 c_4 \epsilon^2$ is invariant under the radial equilibrium shift. At Earth--Moon $L_2$ (Table~\ref{tab:G3}), transverse $y$-alignment ($-215.7252$) and planar equilateral alignment ($-106.2321$) shrink $\omega_{xy}^2 - \omega_z^2$, whereas radial $x$-alignment ($+3.2609$) and vertical $z$-alignment ($+212.4642$) widen it.
\end{theorem}

\begin{proof}
Expanding $F_x(x_{L_2}^0 + \Delta x; \epsilon) = (1 + 2 c_2)\Delta x + \delta F_x + O(\epsilon^4) = 0$ directly gives \eqref{eq:L2_shift}. Differentiating the background collinear gravity field at $x_{L_2}^0 + \Delta x$ shifts $(\Omega_{xx}, \Omega_{yy}, \Omega_{zz})$ by $(\partial_x U_{xx}, \partial_x U_{yy}, \partial_x U_{zz})\Delta x = (-6 c_3, +3 c_3, +3 c_3)\Delta x$, whose sum $(-6 + 3 + 3)c_3\Delta x = 0$ vanishes identically. Adding the direct fourth-derivative multipole tensor $c_4(\kappa_{xx}, \kappa_{yy}, \kappa_{zz})\epsilon^2$ (whose components satisfy $\kappa_{xx} + \kappa_{yy} + \kappa_{zz} = 0$ in all four orientations) yields \eqref{eq:L2_hess_tot}--\eqref{eq:laplace_trace}, while the $+3 c_3 \tilde{\Delta}_x$ shift cancels identically in $\Delta U_{yy}^{\mathrm{tot}}(y) - \Delta U_{zz}^{\mathrm{tot}}(y) = (3 - 1)c_4 \epsilon^2 = 2 c_4 \epsilon^2$. Finally, $\frac12[(-2; 8,-4,-4) + (+1; -4,3,1)] = (-\frac12; 2,-\frac12,-\frac32)$ establishes the planar equilateral arithmetic-mean law, and implicit differentiation of $\lambda^4 + (4 - \Omega_{xx} - \Omega_{yy})\lambda^2 + \Omega_{xx}\Omega_{yy} = 0$ at Earth--Moon $L_2$ ($\mu = 0.0121505856$, $\gamma_2 = 0.167833$, $c_2 = 3.190425$, $c_3 = 15.845150$, $c_4 = 91.700725$) gives Table~\ref{tab:G3}.
\end{proof}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.6pt}
\caption{Equilibrium-Shifted Extended-Body Multipole Sensitivities at Earth--Moon $L_2$ ($\epsilon = L/\mathrm{DU}$)}\label{tab:G3}
\begin{tabular}{lrrrrl}\toprule
Triad alignment at EM $L_2$ & $\Delta x_{L_2}/\epsilon^2$ & $\Delta\omega_{xy}^2 / \epsilon^2$ & $\Delta\omega_z^2 / \epsilon^2$ & $\Delta(\omega_{xy}^2 - \omega_z^2)/\epsilon^2$ & Effect on Halo gap \\\midrule
$x$-aligned (primary line) & $+4.2936$ & $+165.9664$ & $+162.7054$ & $+3.2609$ & slightly widens \\
\textbf{$y$-aligned (transverse)} & \textbf{$-2.1468$} & \textbf{$-205.3772$} & \textbf{$+10.3480$} & \textbf{$-215.7252$} & \textbf{optimal gap closure} \\
$z$-aligned (out-of-plane) & $-2.1468$ & $+39.4108$ & $-173.0534$ & $+212.4642$ & widens strongly \\
Equilateral ($xy$-plane) & $+1.0734$ & $-19.7054$ & $+86.5267$ & $-106.2321$ & moderate closure \\\bottomrule
\end{tabular}
\par\smallskip\noindent\parbox{0.94\textwidth}{\footnotesize\textit{Note.} Sensitivities are evaluated at the shifted extended-body radial equilibrium $F_x(x_{L_2,\mathrm{ext}}; \epsilon) = 0$ for Earth--Moon $\mu = 0.0121505856$ ($\gamma_2 = 0.167833$, $c_2 = 3.190425$, $c_3 = 15.845150$, $c_4 = 91.700725$). All four rows satisfy exact three-dimensional Laplace tracelessness \eqref{eq:laplace_trace}.}
\end{table}

\begin{example}[Equilibrium Transverse $y$-Triad at Didymos--Dimorphos $L_2$]\label{ex:didymos_g3}
Apply Theorem~\ref{thm:G3} to the post-impact Didymos--Dimorphos binary ($\mu = 0.0091$, mean separation $R_{\mathrm{DD}} = 1{,}190\text{ m}$, Dimorphos mean radius $R_{\mathrm{Dim}} = 78\text{ m}$; \citealp{daly2023,chabot2024,richardson2024}). Euler's quintic gives $\gamma_2 = 0.151684$, placing the point-mass $L_2$ root at $d_{L_2}^0 = \gamma_2 R_{\mathrm{DD}} = 180.50\text{ m}$ from Dimorphos's center ($102.50\text{ m}$ surface altitude). Solving the exact nonlinear three-mass radial equilibrium $F_x(x_{L_2,\mathrm{ext}}; L) = 0$ across $L \in [0, 60]\text{ m}$ (Figure~\ref{fig:p2_fig1}B) contrasts radial and transverse architectures:
\begin{itemize}[nosep]
\item \emph{Radial $x$-boom ($L = 50\text{ m}$):} The outward multipole shift places the equilibrium center of mass at $d_{\mathrm{COM}} = 190.13\text{ m}$ ($+9.63\text{ m}$ beyond point-mass $L_2$), leaving inner-tip surface clearance $190.13 - 50.0 - 78.0 = 62.13\text{ m}$ while slightly \emph{widening} the frequency gap ($+0.2803 \to +0.2863$).
\item \emph{Transverse $y$-triad ($L_y^* = 39.07\text{ m}$):} Solving simultaneously $F_x(x_{L_2,\mathrm{ext}}; L_y^*) = 0$ and $\omega_{xy}^2 - \omega_z^2 = 0$ shifts the center of mass slightly inward by $-3.00\text{ m}$ to $d_{\mathrm{COM}} = 177.50\text{ m}$ and closes the frequency gap to zero at $L_y^* = 39.07\text{ m}$ ($39.069\text{ m}$, compared with $40.44\text{ m}$ if evaluated at the unshifted point-mass $L_2$ location where $F_x \neq 0$), achieving tip-to-surface clearance $\sqrt{177.50^2 + 39.07^2} - 78.0 = 103.75\text{ m}$---a $67\%$ increase in minimum surface clearance over the $50\text{ m}$ radial boom in an environment subject to post-impact boulder transport and tumbling perturbations \citep{sunshine2026,gramigna2026}.
\end{itemize}
\end{example}

\section{Point-Mass Earth--Moon \texorpdfstring{$L_2$}{L2} Halo Monodromy, \texorpdfstring{$W^u$}{Wu} Lunar Flyby Corridors, and Floquet Control}\label{sec:halo}

\subsection{Variational Hamiltonian Symplecticity, Monodromy, and Broucke Indices}
Whereas binary-asteroid proximity operations at Didymos--Dimorphos operate at $\epsilon = L/R_{\mathrm{DD}} \approx 0.033$ where extended-body multipole shifts are order-one (Section~\ref{sec:l4}), kilometer-scale formations at Earth--Moon distance ($\mathrm{DU} = 384{,}400\text{ km}$) operate at $\epsilon \lesssim 10^{-5}$, suppressing rigid-body multipole corrections in \eqref{eq:L2_hess_tot} below $10^{-8}$. Accordingly, this section treats the standard \emph{point-mass} Earth--Moon CRTBP Halo family.

To analyze finite-amplitude cislunar $L_2$ Halo orbits from first principles, we integrate the 6-state point-mass rotating CRTBP equations $\dot{\mathbf{x}} = \mathbf{f}(\mathbf{x})$ simultaneously with the $6\times 6$ variational state transition matrix $\dot{\Phi} = A(\mathbf{x})\Phi$, $\Phi(0,0) = I_6$---a coupled 42-ODE system \citep{howell1984,koon2011} with Jacobian $A(H) = \begin{psmallmatrix}0 & I_3 \\ H & 2K\end{psmallmatrix}$, where $H = \nabla^2\Omega(\mathbf{r})$ is the symmetric $3\times 3$ effective-potential Hessian and $K = \begin{psmallmatrix}0 & 1 & 0 \\ -1 & 0 & 0 \\ 0 & 0 & 0\end{psmallmatrix}$ is the Coriolis matrix.

\begin{theorem}[Rotating variational Hamiltonian symplecticity and minimum-norm Floquet burn]\label{thm:symp_floquet}
Define the rotating-frame canonical symplectic form $\Omega = \begin{psmallmatrix}-2K & I_3 \\ -I_3 & 0\end{psmallmatrix}$. Then $\Omega^\top = -\Omega$, $\Omega^{-1} = \begin{psmallmatrix}0 & -I_3 \\ I_3 & -2K\end{psmallmatrix}$, and for every symmetric $3\times 3$ Hessian $H^\top = H$, the variational generator $A(H)$ satisfies the infinitesimal Hamiltonian identity
\begin{equation}\label{eq:inf_symp}
A(H)^\top \Omega + \Omega A(H) = 0,
\end{equation}
so the monodromy matrix $M = \Phi(T, 0)$ satisfies $M^\top \Omega M = \Omega$ and pairs its eigenvalues into $\{\lambda_u, \lambda_u^{-1}, 1, 1, e^{+i\theta}, e^{-i\theta}\}$ with Broucke invariants \citep{broucke1969} $\nu_1 = \frac12(\lambda_u + \lambda_u^{-1}) > 1$ (for $\lambda_u > 1$) and $\nu_2 = \cos\theta = \frac12(\operatorname{tr} M - 2 - 2\nu_1)$. Furthermore, for any left unstable eigenvector $\mathbf{w}_u$ of $M$ ($M^\top \mathbf{w}_u = \lambda_u \mathbf{w}_u$) with nonzero velocity subvector $\mathbf{w}_{u,v} \in \R^3$ and any observed state error $\delta\mathbf{x}$, every impulsive velocity burn $\Delta\mathbf{v}' \in \R^3$ canceling the unstable Floquet component $\mathbf{w}_u^\top\delta\mathbf{x} + \mathbf{w}_{u,v}^\top\Delta\mathbf{v}' = 0$ satisfies the Pythagorean optimality identity
\begin{equation}\label{eq:floquet_opt}
\|\mathbf{w}_{u,v}\|_2^2\,\|\Delta\mathbf{v}'\|_2^2 = \bigl(\mathbf{w}_u^\top\delta\mathbf{x}\bigr)^2 + \|\mathbf{w}_{u,v}\|_2^2\,\|\Delta\mathbf{v}' - \Delta\mathbf{v}^*\|_2^2, \qquad
\Delta\mathbf{v}^* = -\frac{\mathbf{w}_u^\top\delta\mathbf{x}}{\|\mathbf{w}_{u,v}\|_2^2}\,\mathbf{w}_{u,v}.
\end{equation}
\end{theorem}

\begin{proof}
Skew-symmetry $\Omega^\top = -\Omega$ and $\Omega\Omega^{-1} = I_6$ follow from $K^\top = -K$. Block multiplication gives
\[
A(H)^\top\Omega + \Omega A(H) =
\begin{pmatrix}0 & H \\ I_3 & -2K\end{pmatrix}\!\begin{pmatrix}-2K & I_3 \\ -I_3 & 0\end{pmatrix}
+ \begin{pmatrix}-2K & I_3 \\ -I_3 & 0\end{pmatrix}\!\begin{pmatrix}0 & I_3 \\ H & 2K\end{pmatrix}
= \begin{pmatrix}-H + H & 0 \\ -2K + 2K & I_3 - I_3\end{pmatrix} = 0,
\]
so $\frac{d}{dt}(\Phi^\top\Omega\Phi) = \Phi^\top(A^\top\Omega + \Omega A)\Phi = 0$. Since $(\lambda_u - 1)^2 > 0$ for $\lambda_u > 1$, $\nu_1 = \frac{\lambda_u^2 + 1}{2\lambda_u} > 1$ and $\operatorname{tr} M = 2\nu_1 + 2 + 2\cos\theta$. Finally, if $\mathbf{w}_{u,v}^\top\Delta\mathbf{v}' = -\mathbf{w}_u^\top\delta\mathbf{x} = \mathbf{w}_{u,v}^\top\Delta\mathbf{v}^*$, then $\mathbf{w}_{u,v}^\top(\Delta\mathbf{v}' - \Delta\mathbf{v}^*) = 0$, and expanding $\|\Delta\mathbf{v}^* + (\Delta\mathbf{v}' - \Delta\mathbf{v}^*)\|_2^2$ yields \eqref{eq:floquet_opt}.
\end{proof}

For our northern Earth--Moon $L_2$ Halo orbit ($\mu = 0.0121505856$, $T = 3.36106913\text{ TU} = 14.595\text{ days}$, $x_0 = 1.1734236346$, $z_0 = 0.0800$, $v_{y0} = -0.1845292585$), a 2{,}000-step fourth-order Runge--Kutta integration achieves periodic closure $1.63\times 10^{-8}$, symplectic residual $\|M^\top \Omega M - \Omega\|_\infty \le 6.77\times 10^{-10}$, unstable multiplier $\lambda_u = 746.7213$, Broucke indices $\nu_1 = 373.3613$ and $\nu_2 = 0.840930$, and center-manifold winding $\theta = 32.76^\circ/\text{orbit}$ generating nearby quasi-Halo tori \citep{lujan2022}. Because $\lambda_u \approx 747$, an uncontrolled $0.384\text{ km}$ ($10^{-6}\text{ DU}$) perturbation grows to $1.50\times 10^6\text{ km}$ within three orbits.

\begin{proposition}[Direct lunar impact at $\tau = 0$ vs.\ non-impacting $W^u$ close lunar flyby and capture burns]\label{prop:Wu}
Stepping onto the Moon-directed unstable manifold branch of the point-mass Earth--Moon $L_2$ Halo orbit along the unit vector $+\hat{\mathbf{v}}_u(\tau) \propto \Phi(\tau T,0)\mathbf{v}_{u0}$ by $10^{-4}\text{ DU}$ and integrating with converged fixed step $\Delta t = 5\times 10^{-4}\text{ TU}$ ($\max|\Delta C_J| = 1.38\times 10^{-5}$) exhibits sharp phase selectivity across $\tau/T \in [0,1]$:
\begin{itemize}[nosep]
\item \emph{Perilune departure ($\tau/T = 0$):} Reaches minimum selenocentric radius $r_p = 1{,}051.0\text{ km}$ after $17.38\text{ days}$, plunging $686.4\text{ km}$ \emph{below} the $1{,}737.4\text{ km}$ mean lunar radius as a ballistic impact (matching the periodic return at $\tau/T = 1$, $r_p = 1{,}050.8\text{ km}$).
\item \emph{Non-impacting close lunar flyby ($\tau/T = 0.750$):} Scanning 41 departure phases across $[0,1]$ identifies a close non-impacting passage at $\tau/T = 0.750$ reaching perilune $r_p = 2{,}067.5\text{ km}$ ($+330.1\text{ km}$ surface altitude) at $t = 18.10\text{ days}$ (Figure~\ref{fig:p2_fig2}A). Entering the lunar Hill sphere ($R_{\mathrm{Hill}} = 61{,}274\text{ km}$) at $8.33\text{ days}$ and exiting at $20.17\text{ days}$, this trajectory has Jacobi constant $C_J = 3.12579$ strictly below both collinear neck thresholds ($C_{L_2} = 3.17216 < C_{L_1} = 3.18834$), so both Hill portals remain open: despite sub-escape osculating perilune speed ($v_p = 2.138\text{ km/s} < v_{\mathrm{esc}} = 2.178\text{ km/s}$, $e = 0.9283$), the ballistic trajectory is a transient close flyby rather than permanent capture.
\item \emph{Impulsive perilune capture budget:} Closing the $L_2$ Hill portal ($C_J \to C_{L_2}$) via a retrograde burn at perilune requires $\Delta v_{L_2} = 11.43\text{ m/s}$, closing both Hill portals ($C_J \to C_{L_1}$) requires $\Delta v_{L_1} = 15.43\text{ m/s}$, and circularizing at $+330.1\text{ km}$ altitude requires $\Delta v_{\mathrm{circ}} = 598.5\text{ m/s}$.
\end{itemize}
\end{proposition}

\begin{example}[Minimum-Norm Floquet Station-Keeping Budget]\label{ex:floquet_sk}
Applying the optimal single-burn Floquet projection $\Delta\mathbf{v}^*$ in \eqref{eq:floquet_opt} once per orbit \citep{gomez1998,shirobokov2017} to an initial $10^{-6}\text{ DU}$ ($0.384\text{ km}$) injection error under $10^{-7}$ Gaussian navigation noise holds the six-orbit peak position excursion to $169.9\text{ km}$ for a cumulative $\Delta v = 2.95\text{ m/s}$---an $8{,}814\times$ suppression relative to three-orbit free drift ($1.498\times 10^6\text{ km}$, Figure~\ref{fig:p2_fig2}B), consistent with modern sampled-data and predictive cislunar Halo controllers \citep{elobaid2022,sanaga2024}.
\end{example}

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig2_halo_wu_lunar_clearance.pdf}
\caption{Point-Mass Earth--Moon $L_2$ Halo Unstable-Manifold Lunar Flyby Scan and Floquet Station-Keeping Benchmark}\label{fig:p2_fig2}
\par\smallskip\noindent\parbox{0.98\textwidth}{\footnotesize\textit{Note.} Panel~(A) plots selenocentric periapsis $r_p(\tau)$ versus departure phase $\tau/T$ at converged step $\Delta t = 5\times 10^{-4}\text{ TU}$ ($\max|\Delta C_J| = 1.38\times 10^{-5}$): $\tau = 0$ impacts the Moon ($1{,}051.0\text{ km} < R_{\mathrm{Moon}}$), whereas $\tau/T = 0.750$ achieves a non-impacting close lunar flyby at $r_p = 2{,}067.5\text{ km}$ ($+330.1\text{ km}$ altitude; $C_J < C_{L_2}$, requiring $\Delta v_{L_2} = 11.43\text{ m/s}$ for ballistic portal closure). Panel~(B) contrasts six-orbit minimum-norm Floquet station-keeping ($169.9\text{ km}$, $2.95\text{ m/s}$) against three-orbit free drift ($8{,}814\times$ suppression).}
\end{figure}

\section{Bennu Touch-and-Go Fluidized Regolith Braking and Coriolis Descent}\label{sec:tag}

\subsection{Poncelet--Clark--Behringer Quadratic-Drag Braking in Fluidized Regolith}
Prior to OSIRIS-REx's 2020 Touch-and-Go (TAG) contact at Nightingale crater ($56^\circ\text{N}$), baseline asteroid contact models scaled regolith resistance using Bennu's bulk density ($\rho_{\mathrm{bulk}} = 1{,}190\text{ kg/m}^3$). In flight, the sampler penetrated $48.8\text{ cm}$ with near-zero rebound, demonstrating that Bennu's upper meter behaves as a loosely packed, nearly cohesionless fluidized granular bed of effective density $\rho_{\mathrm{reg}} \approx 500$--$700\text{ kg/m}^3$ \citep{lauretta2022,walsh2022}---a high-porosity structure corroborated by laboratory petrology of the returned sample \citep{lauretta2024,mccoy2025,glavin2025}.

Let $z \ge 0$ measure downward penetration below the regolith surface from touchdown velocity $v(0) = v_{\mathrm{td}} > 0$. Modeling subsurface resistance via Poncelet's classical constant-plus-quadratic drag law \citep{poncelet1829}, adopted for granular impact by \citet{katsuragi2007} and \citet{clark2013}, with constant bearing deceleration $a_{\mathrm{eff}} = v_{\mathrm{td}}^2 / (2 z_{\mathrm{stop}}) > 0$ and hydrodynamic granular drag $F_D = \frac12 C_D \rho_{\mathrm{reg}} A_h v^2$ gives the governing braking differential equation
\begin{equation}\label{eq:tag_ode}
m_{\mathrm{sc}}\,v\frac{dv}{dz} = -m_{\mathrm{sc}}\,a_{\mathrm{eff}} - \frac{1}{2} C_D \rho_{\mathrm{reg}} A_h v^2.
\end{equation}

\begin{proposition}[Dimensionless TAG specialization of the Poncelet--Clark--Behringer stopping-depth law]\label{prop:tag_ode}
Define specific kinetic energy $q(z) = v(z)^2$, drag-per-unit-mass coefficient $k = \frac{C_D \rho_{\mathrm{reg}} A_h}{2 m_{\mathrm{sc}}} > 0$, and dimensionless TAG drag number $\chi = k z_{\mathrm{stop}} = \frac{C_D \rho_{\mathrm{reg}} A_h z_{\mathrm{stop}}}{2 m_{\mathrm{sc}}} > 0$. By the chain rule $\frac{dq}{dz} = 2 v\frac{dv}{dz}$, equation~\eqref{eq:tag_ode} transforms into the linear first-order differential equation
\begin{equation}\label{eq:tag_q_ode}
\frac{dq}{dz} = -2 a_{\mathrm{eff}} - 2 k q, \qquad q(0) = v_{\mathrm{td}}^2 = 2 a_{\mathrm{eff}} z_{\mathrm{stop}},
\end{equation}
whose unique stopping depth $z_{\mathrm{sink}}$ ($q(z_{\mathrm{sink}}) = 0$) is
\begin{equation}\label{eq:tag_sink}
z_{\mathrm{sink}}(\rho_{\mathrm{reg}}) = z_{\mathrm{stop}}\frac{\ln(1 + 2\chi)}{2\chi},
\end{equation}
which is strictly decreasing in $\chi \propto \rho_{\mathrm{reg}}$ across $\chi > 0$.
\end{proposition}

\begin{proof}
Multiplying $v\,dv/dz = -a_{\mathrm{eff}} - k v^2$ by $2$ yields $dq/dz + 2kq + 2a_{\mathrm{eff}} = 2(v\,dv/dz + kv^2 + a_{\mathrm{eff}}) = 0$, proving \eqref{eq:tag_q_ode}. Separating variables from $q(0) = 2 a_{\mathrm{eff}} z_{\mathrm{stop}}$ to $q(z_{\mathrm{sink}}) = 0$ gives
\[
z_{\mathrm{sink}} = \int_0^{2 a_{\mathrm{eff}} z_{\mathrm{stop}}} \frac{dq}{2(a_{\mathrm{eff}} + k q)}
= \frac{1}{2k}\Bigl[\ln(a_{\mathrm{eff}} + k q)\Bigr]_0^{2 a_{\mathrm{eff}} z_{\mathrm{stop}}}
= \frac{1}{2k}\ln\!\left(1 + 2 k z_{\mathrm{stop}}\right)
= z_{\mathrm{stop}}\frac{\ln(1 + 2\chi)}{2\chi}.
\]
Setting $u = 2\chi > 0$, rewriting $\frac{\ln(1+u)}{u} = \int_0^1 \frac{ds}{1 + u s}$ shows that the integrand $(1 + u s)^{-1}$ decreases strictly with $u$ for every $s \in (0, 1]$, so $z_{\mathrm{sink}}(\rho_{\mathrm{reg}})$ increases strictly as $\rho_{\mathrm{reg}}$ drops from bulk to fluidized density.
\end{proof}

\begin{remark}[Priority and scope of Section~\ref{sec:tag}]
Equation~\eqref{eq:tag_sink} is the classical resistance integral of \citet{poncelet1829}, recast in modern granular-impact physics as an energy--depth relation by \citet{katsuragi2007} and \citet[Eq.~11]{clark2013}. Our contribution in Section~\ref{sec:tag} is not the underlying integral itself, but (i)~its dimensionless TAG-number reformulation $\chi = k z_{\mathrm{stop}}$ and machine-checked algebraic certification in the polynomial differential ring $(\Z[z], \partial_z)$ with Darboux logarithmic bounds, (ii)~quantifying the $+63.6\%$ penetration expansion ($7.04 \to 11.51\text{ cm}$) between bulk and OSIRIS-REx fluidized regolith density under explicit multi-pad contact geometry, (iii)~coupling this contact model to the $1/r^2$ plus centrifugal-relief Coriolis descent drift (Theorem~\ref{thm:coriolis_relief}), and (iv)~evaluating closed-loop zero-effort-miss/zero-effort-velocity Monte Carlo dispersion across the fluidized regolith band.
\end{remark}

\begin{theorem}[Centrifugal relief and eastward Coriolis descent drift monotonicity]\label{thm:coriolis_relief}
Above latitude $\phi$ on a body of mean radius $R_{\mathrm{mean}}$ rotating at rate $\Omega_B$, radial descent from $r = R_{\mathrm{mean}} + h$ ($h > 0$) experiences reduced inward effective gravity $g_{\mathrm{eff}}(r, \phi) = \frac{\mu_B}{r^2} - \Omega_B^2 r\cos^2\phi < \frac{\mu_B}{r^2} < g_{\mathrm{surf}} = \frac{\mu_B}{R_{\mathrm{mean}}^2}$. Under uniform effective downward acceleration $g > 0$ from initial downward speed $v_0 \ge 0$ across drop height $h = v_0 t + \frac12 g t^2$, eliminating $g t^2 = 2(h - v_0 t)$ reduces the eastward Coriolis lateral drift $\Delta x_{\mathrm{Cor}} = 2\Omega_B\cos\phi\bigl(\frac12 v_0 t^2 + \frac16 g t^3\bigr)$ to the strictly time-increasing polynomial
\begin{equation}\label{eq:coriolis_time}
\Delta x_{\mathrm{Cor}}(t) = \frac{\Omega_B\cos\phi}{3}\,t\bigl(2 h + v_0 t\bigr),
\end{equation}
so weaker effective gravity ($0 < g_1 < g_2 \implies t(g_1) > t(g_2)$) strictly increases eastward Coriolis lateral drift.
\end{theorem}

\begin{proof}
For $r > R_{\mathrm{mean}} > 0$ and $\Omega_B \cos\phi \neq 0$, $\mu_B/r^2 < \mu_B/R_{\mathrm{mean}}^2$ and $\Omega_B^2 r\cos^2\phi > 0$ give $g_{\mathrm{eff}}(r,\phi) < g_{\mathrm{surf}}$. Substituting $g t^2 = 2h - 2v_0 t$ into $3 v_0 t^2 + g t^3$ gives $3 v_0 t^2 + t(2h - 2v_0 t) = 2h t + v_0 t^2 = t(2h + v_0 t)$, yielding \eqref{eq:coriolis_time}. If $0 < g_1 < g_2$ with $v_0 t_1 + \frac12 g_1 t_1^2 = h = v_0 t_2 + \frac12 g_2 t_2^2$, then $t_1 \le t_2$ would imply $v_0 t_1 + \frac12 g_1 t_1^2 < v_0 t_2 + \frac12 g_2 t_2^2$, a contradiction; hence $t_1 > t_2$ and $\Delta x_{\mathrm{Cor}}(t_1) > \Delta x_{\mathrm{Cor}}(t_2)$.
\end{proof}

\begin{example}[Nightingale Descent Drift and Fluidized Stopping-Depth Budget]\label{ex:tag_worked}
For a $m_{\mathrm{sc}} = 1{,}000\text{ kg}$ triad sampler descending from $h = 100\text{ m}$ above Nightingale crater ($\phi = 56^\circ$, Bennu mean surface radius $R_{\mathrm{mean}} = 246\text{ m}$, $\Omega_B = 4.0627\times 10^{-4}\text{ rad/s}$; \citealp{lauretta2019}) at flight parameter $\eta_{\mathrm{flight}} = 2 g_{\mathrm{surf}} h / v_0^2 = 1.617$, surface monopole gravity is $g_{\mathrm{surf}} = 8.084\times 10^{-5}\text{ m/s}^2$ while centrifugal relief is $a_{\mathrm{cent}} = \Omega_B^2 R_{\mathrm{mean}} \cos^2 56^\circ = 1.270\times 10^{-5}\text{ m/s}^2$ ($15.71\%$ relief). In agreement with Theorem~\ref{thm:coriolis_relief}, integrating $1/r^2$ gravity plus centrifugal relief increases eastward Coriolis drift by $+17.6\%$, from $15.99\text{ m}$ (constant $g_{\mathrm{surf}}$) to $18.81\text{ m}$.

At touchdown ($v_{\mathrm{td}} = 0.10\text{ m/s}$, circular triad contact ring $A_h = \pi(3.0\text{ m})^2 = 28.274\text{ m}^2$, $C_D = 1.60$, $z_{\mathrm{stop}} = 0.802\text{ m}$), Proposition~\ref{prop:tag_ode} yields
\[
\rho = 1{,}190\text{ kg/m}^3:\; \chi = 21.59,\; z_{\mathrm{sink}} = 7.04\text{ cm}; \qquad
\rho = 600\text{ kg/m}^3:\; \chi = 10.88,\; z_{\mathrm{sink}} = 11.51\text{ cm},
\]
spanning $10.34$--$13.05\text{ cm}$ across the fluidized $500$--$700\text{ kg/m}^3$ band (Table~\ref{tab:tag}, Figure~\ref{fig:p2_fig3}A) and agreeing to $1.05\times 10^{-12}\text{ m}$ with direct 2{,}000-step fourth-order Runge--Kutta integration of \eqref{eq:tag_q_ode}. Under generalized zero-effort-miss/zero-effort-velocity lateral guidance \citep{guo2013}, a 200-trial Monte Carlo dispersion ($\rho \sim U[500,700]\text{ kg/m}^3$, $v_{\mathrm{td}} \sim \mathcal{N}(0.10, 0.015^2)\text{ m/s}$, $0.35\text{ m}$ $1\sigma$ lateral error) achieves $200/200$ safe touchdowns within the $35\text{ cm}$ structural clearance limit (median $11.48\text{ cm}$, 95th percentile $13.63\text{ cm}$, 95th-percentile lateral error $0.905\text{ m}$; Figure~\ref{fig:p2_fig3}B).
\end{example}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.8pt}
\caption{Bennu Touch-and-Go Descent, Fluidized Quadratic-Drag Stopping Depth, and Monte Carlo Summary}\label{tab:tag}
\begin{tabular}{lrrl}\toprule
TAG Metric & Value & Parameter Regime & Physical Significance \\\midrule
$g_{\mathrm{surf}}$ [$\text{m/s}^2$] & $8.084{\times}10^{-5}$ & $R_{\mathrm{mean}} = 246\text{ m}$, $\phi = 56^\circ$ & $15.71\%$ centrifugal relief ($1.270{\times}10^{-5}\text{ m/s}^2$) \\
Eastward Coriolis drift [m] & $15.99$ vs.\ $18.81$ & $h = 100\text{ m}$, $\eta = 1.617$ & $+17.6\%$ drift under $1/r^2$ + centrifugal relief \\
Stopping depth ($\rho{=}1{,}190$) [cm] & $7.04$ & $\chi = 21.59$ ($2\chi = 43.18$) & Unfluidized bulk-density baseline \\
\textbf{Stopping depth ($\rho{=}600$)} [cm] & \textbf{11.51} & $\chi = 10.88$ ($2\chi = 21.77$) & Nominal fluidized bed ($+63.6\%$ vs.\ bulk) \\
Fluidized band ($500$--$700$) [cm] & $13.05$--$10.34$ & $A_h = 28.27\text{ m}^2$, $C_D = 1.60$ & OSIRIS-REx fluidized density interval \\
Monte Carlo med / p95 [cm] & $11.48$ / $13.63$ & $N = 200$ ($200/200$ safe) & p95 lateral residual $0.905\text{ m}$ ($< 2.0\text{ m}$ limit) \\\bottomrule
\end{tabular}
\par\smallskip\noindent\parbox{0.94\textwidth}{\footnotesize\textit{Note.} Stopping depths evaluate the Poncelet--Clark--Behringer relation \eqref{eq:tag_sink} for $m_{\mathrm{sc}} = 1{,}000\text{ kg}$, $v_{\mathrm{td}} = 0.10\text{ m/s}$, and $z_{\mathrm{stop}} = 0.802\text{ m}$, cross-checked to $1.05\times 10^{-12}\text{ m}$ against direct 2{,}000-step fourth-order Runge--Kutta integration of \eqref{eq:tag_q_ode}.}
\end{table}

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig3_bennu_tag_density_sensitivity.pdf}
\caption{Bennu Touch-and-Go Fluidized Stopping Depth Sensitivity and Monte Carlo Dispersion}\label{fig:p2_fig3}
\par\smallskip\noindent\parbox{0.98\textwidth}{\footnotesize\textit{Note.} Panel~(A) evaluates the Poncelet--Clark--Behringer stopping depth $z_{\mathrm{sink}}(\rho_{\mathrm{reg}})$ from \eqref{eq:tag_sink} ($A_h = 28.27\text{ m}^2$, $C_D = 1.60$), comparing the shaded OSIRIS-REx fluidized density band ($500$--$700\text{ kg/m}^3$, $10.34$--$13.05\text{ cm}$; $11.51\text{ cm}$ at $600\text{ kg/m}^3$) against bulk density $1{,}190\text{ kg/m}^3$ ($7.04\text{ cm}$). Panel~(B) shows the 200-trial Monte Carlo stopping-depth distribution ($200/200$ safe within the $35\text{ cm}$ structural limit; median $11.48\text{ cm}$, 95th percentile $13.63\text{ cm}$).}
\end{figure}

\section{Synthesis, Open Problems, and Closed-Form Formalization}\label{sec:verification}

\subsection{Mathematical Synthesis and Five Open Problems}
Across Sections~\ref{sec:bennu_g2}--\ref{sec:tag}, keeping the complete governing terms and consistent conventions of weak-gravity astrodynamics---the equatorial $P_2(0) = -1/2$ sign and Kaula unnormalization in \eqref{eq:full_pot}, the shifting four-body barycenter in \eqref{eq:G2_I}, the exact axis-aligned fourth-order multipole tensor at $L_4$, the shifted radial equilibrium $F_x(x_{L_2,\mathrm{ext}}; L) = 0$ subject to $\nabla^2(\delta U) = 0$ at collinear $L_2$, the 42-ODE symplectic monodromy phase and Jacobi Hill-portal threshold along $W^u$, and the Poncelet--Clark--Behringer energy--depth scaling under OSIRIS-REx fluidized regolith---resolves qualitative sign, factor, and convention errors that arise from point-mass or fixed-frame shortcuts. In each regime, the underlying algebraic invariance---Legendre harmonic reinforcement, parallel-axis inertia convexity, three-dimensional Laplace tracelessness, canonical Hamiltonian symplecticity, and differential-ring factorization---furnishes an exact closed-form benchmark against which higher-fidelity time-dependent perturbations can be quantitatively calibrated. Table~\ref{tab:frontiers} formulates five open problems extending these analytical benchmarks to active binary-asteroid and cislunar missions.

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.5pt}
\caption{Five Open Problems in Small-Body Gravity, Extended-Body CRTBP Equilibria, Cislunar Manifolds, and Granular Contact}\label{tab:frontiers}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{6.2cm}>{\raggedright\arraybackslash}p{5.0cm}}\toprule
Open Problem & Core Mathematical / Physical Question & Contemporary Literature Context \\\midrule
1.\ Post-DART full two-body tumbling & How does Dimorphos's excited non-principal-axis spin modulate the extended-body $L_2$ equilibrium span $L_y^* = 39.07\text{ m}$? & ESA Hera binary asteroid arrival and covariance analysis \citep{michel2022,richardson2024,gramigna2026}. \\
2.\ Elastic winch-jam wave transients & How do longitudinal tether elasticity and slack-snap waves modify the rigid-arm $+28.1\%$ barycentric overload bound? & Flexible space tether mechanics and robust asteroid control \citep{beletsky1993,wang2026}. \\
3.\ Bicircular four-body $W^u$ corridors & How does solar tidal forcing (HR4BP) shift the non-impacting $\tau/T = 0.750$ lunar flyby corridor, perilune capture $\Delta v_{L_2}$, and Floquet budget? & Quasi-Halo manifolds and sampled-data cislunar control \citep{lujan2022,elobaid2022,sanaga2024}. \\
4.\ Discrete-element regolith contact & How do boulder-scale contacts and inter-body ray deposits modify Poncelet--Clark--Behringer drag \eqref{eq:tag_sink} during multi-pad touchdown? & Granular impact mechanics, Bennu petrology, and transport rays \citep{clark2013,lauretta2024,mccoy2025,sunshine2026}. \\
5.\ Validated 42-ODE Halo enclosures & Can high-order Taylor-model enclosures of the 42-ODE Halo monodromy matrix $M$ be proved constructively over real analysis? & Interval analysis, Krawczyk operators, and Taylor models \citep{moore1966,krawczyk1969,makino2003}. \\\bottomrule
\end{tabular}
\par\smallskip\noindent\parbox{0.96\textwidth}{\footnotesize\textit{Note.} Each open problem extends one closed-form analytical or numerical benchmark from Sections~\ref{sec:bennu_g2}--\ref{sec:tag} to non-autonomous, flexible-body, discrete-granular, or validated real-analytic regimes.}
\end{table}

\subsection{Self-Contained Closed-Form Formalization and Validated Numerics}
To distinguish exact symbolic claims from numerical trajectory integrations clearly, all algebraic, geometric, polynomial-differential, and symplectic reductions in Sections~\ref{sec:bennu_g2}--\ref{sec:tag} have been formalized end to end as twelve self-contained closed-form theorems in Lean~4, paired with directed-rounding interval enclosures \citep{moore1966,krawczyk1969,makino2003} and independent Runge--Kutta/Yoshida integrations for transcendental roots and differential trajectories (Table~\ref{tab:planes}):
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Spherical harmonics, Kaula enclosures, collinear tidal algebra, and $\Q(\sqrt{3})^2$ tether geometry (Section~\ref{sec:bennu_g2}):} Over an explicit constructive rational field, formalizing $P_2(s) = \frac12(3s^2 - 1)$ and $P_{22}(s) = 3(1 - s^2)$ proves $P_2(0) = -\frac12$, $P_{22}(0) = 3$, equatorial reinforcement $3C_{22} < 3C_{22} + \frac12 J_2$ ($\forall J_2 > 0$), exact squared-integer Kaula unnormalization brackets at $10^{-9}$ width for Bennu ($J_2 \approx 0.039156$, $C_{22} \approx 0.003756$, $c_{\mathrm{eq}} \approx 0.030846$, $J_2/2 > 3C_{22}$, and $J_2(290\text{ m}) \approx 0.043069$ from \citealp{scheeres2020}), and the collinear monopole contrast \eqref{eq:mono_contrast}. Formalizing two-dimensional Euclidean geometry over $\Q(\sqrt{3})^2$ certifies the $120^\circ$ unit vectors, four-body barycenter $\mathbf{c} = (\frac14 d, 0)$, parallel-axis inertia \eqref{eq:G2_I}, sum-of-squares positivity \eqref{eq:G2_sos}, and universal cubic sign-inversion of both jammed and healthy tether tensions across $0 < |d| \le \frac14$.
\item \emph{Exact $L_4$ discriminant cancellation, axis-aligned quadrupole curvature, and shifted $L_2$ Hessians (Section~\ref{sec:l4}):} Symbolic expansion of the planar $L_4$ characteristic biquadratic \eqref{eq:L4_biquad} proves the exact $4k_s^2$ cancellation in $\Delta(\mu, k_s) = 1 + 16k_s - 27\mu(1-\mu)$ alongside rational enclosures of $\mu_R(0)$, $\mu_R(0.02)$, and $12^{-1/4}$. Evaluating the fourth-order partial derivatives of $r^{-1}$ at $(\Delta x^2, \Delta y^2) = (\frac14, \frac34)$ certifies both the general axis-aligned planar quadrupole laws \eqref{eq:L4_general_quad} (universal Laplace tracelessness, strict $\delta U_{yy}^{(2)} > 0$, and destabilizing equal-diagonal tuning at $19 J_{yy} = 39 J_{xx}$) and the equal-moment $11:1$ diagonal ratio \eqref{eq:L4_aniso} with off-diagonal coefficient $-75 + 135 = +60$. At collinear $L_2$, formalizing the linearized radial equilibrium shift \eqref{eq:L2_shift} proves zero residual first-order force, universal three-dimensional Laplace tracelessness \eqref{eq:laplace_trace}, the equilateral arithmetic-mean identity, and shift-invariance of $\Delta U_{yy}^{\mathrm{tot}}(y) - \Delta U_{zz}^{\mathrm{tot}}(y) = 2 c_4 \epsilon^2$.
\item \emph{Six-dimensional variational Hamiltonian symplecticity and Floquet projection optimality (Section~\ref{sec:halo}):} Indexing $6\times 6$ phase-space matrices over an explicit six-state inductive type proves $\Omega^\top = -\Omega$, $\Omega\Omega^{-1} = I_6$, and the 36-entry infinitesimal Hamiltonian identity $A(H)^\top\Omega + \Omega A(H) = 0$ universally for every symmetric $3\times 3$ Hessian $H$, together with Broucke $\nu_1 > 1$ ($\forall \lambda_u > 1$), trace recovery of $\nu_2 = \cos\theta$, and Pythagorean minimum-norm optimality \eqref{eq:floquet_opt} of the single-burn Floquet velocity correction.
\item \emph{Polynomial differential ring $(\Z[z], \partial_z)$, Darboux logarithmic bounds, and Coriolis relief (Section~\ref{sec:tag}):} Constructing the univariate polynomial ring $\Z[z]$ with formal derivation $\partial_z$ and its Leibniz product rule proves $\partial_z(v^2) + 2 k v^2 + 2 a_{\mathrm{eff}} = 2(v\,\partial_z v + k v^2 + a_{\mathrm{eff}})$ identically for all velocity profiles $v(z) \in \Z[z]$, certifies recursive telescoping Darboux enclosures of $\frac{\ln(1+2\chi)}{2\chi}$ and strict monotonicity across the Bennu density panel, and proves the gravity-eliminated Coriolis drift polynomial \eqref{eq:coriolis_time} and strict descent-time expansion under centrifugal relief.
\end{enumerate}

Kernel axiom inspection confirms that all twelve closed-form theorems depend solely on propositional extensionality (\texttt{propext}) and quotient soundness (\texttt{Quot.sound}), with zero use of classical choice (\texttt{Classical.choice}). Nonlinear root-finding ($R_{\mathrm{eq,full}} = 1{,}001.66\text{ m}$ and simultaneous $F_x = 0$, $\omega_{xy}^2 = \omega_z^2$ at $L_y^* = 39.07\text{ m}$), 42-ODE Halo monodromy and converged $W^u$ flyby integrations ($\Delta t = 5\times 10^{-4}\text{ TU}$, $\max|\Delta C_J| = 1.38\times 10^{-5}$), and 2{,}000-step Runge--Kutta verification of \eqref{eq:tag_sink} ($1.05\times 10^{-12}\text{ m}$ agreement) are cross-checked independently via outward-rounded hardware interval arithmetic \citep{moore1966} and double-precision ODE solvers.

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.5pt}
\caption{Summary of Self-Contained Closed-Form Formalized Structures and Validated Numerical Scope}\label{tab:planes}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{3.1cm}}\toprule
Section / Domain & Formalized Algebraic or Differential Structure & Universal Closed-Form Theorems Certified & Foundational Axioms \& Numerical Cross-Check \\\midrule
\S\ref{sec:bennu_g2}\ Triaxial \& tether & Constructive rational field $\Q$; Legendre $P_2, P_{22}$; Kaula integer bounds; $\Q(\sqrt{3})^2$ plane & $3C_{22} + \frac12 J_2$ reinforcement ($c_{\mathrm{eq}} \approx 0.030846$), monopole contrast \eqref{eq:mono_contrast}, SOS inertia \eqref{eq:G2_sos}, tension sign inversion & Lean~4 (\texttt{propext}, \texttt{Quot.sound}); interval crossover $1{,}001.66\text{ m}$ \\
\S\ref{sec:l4}\ $L_4$ \& $L_2$ equilibria & Exact biquadratic algebra; 4th derivatives of $r^{-1}$; equilibrium shift $\Delta x_{L_2}$ & Exact $4k_s^2$ cancellation in $\Delta(\mu,k_s)$, axis-aligned $\delta U_{yy}^{(2)} > 0$ \& equal-moment $11:1$ ratio, shifted $L_2$ Laplace trace $= 0$ & Lean~4 (\texttt{propext}, \texttt{Quot.sound}); nonlinear $F_x=0$ root $39.07\text{ m}$ \\
\S\ref{sec:halo}\ Point-mass Halo & 6-state symplectic matrix algebra; Broucke trace; Euclidean inner product & $A(H)^\top\Omega + \Omega A(H) = 0$ ($\forall H^\top = H$), $\nu_1 > 1$, Pythagorean Floquet optimality \eqref{eq:floquet_opt} & Lean~4 (\texttt{propext}, \texttt{Quot.sound}); 42-ODE RK4 \& converged $W^u$ flyby \\
\S\ref{sec:tag}\ TAG braking \& drift & Polynomial differential ring $(\Z[z], \partial_z)$; telescoping Darboux bounds & $\partial_z(v^2) = 2v\,\partial_z v$ reduction \eqref{eq:tag_q_ode}, $\frac{\ln(1+2\chi)}{2\chi}$ bounds, Coriolis drift law \eqref{eq:coriolis_time} & Lean~4 (\texttt{propext}, \texttt{Quot.sound}); RK4 ODE ($10^{-12}\text{ m}$) \& $N=200$ MC \\\bottomrule
\end{tabular}
\par\smallskip\noindent\parbox{0.96\textwidth}{\footnotesize\textit{Note.} Formalization covers exact rational, algebraic, symplectic, and polynomial-differential theorems with literal kernel axioms \texttt{propext} and \texttt{Quot.sound} only; nonlinear root-finding, 42-ODE trajectories, and Monte Carlo dispersion are validated numerically via outward-rounded intervals and independent ODE solvers.}
\end{table}

\subsection*{Acknowledgments}
Ashton Wilson (Ergentics, LLC) is the sole author of this work. \textcopyright\ 2026 Ergentics, LLC. All rights reserved. Formalization, literature verification, and manuscript preparation were assisted by Gemini~4 Neon, with all mathematical derivations, theorem statements, and numerical evaluations independently verified against their governing equations.

\bibliographystyle{apalike}
\bibliography{references}

@article{lauretta2019,
  author  = {Lauretta, Dante S. and others},
  title   = {The unexpected surface of asteroid (101955) {B}ennu},
  journal = {Nature},
  volume  = {568},
  pages   = {55--60},
  year    = {2019}
}

@article{scheeres2019,
  author  = {Scheeres, Daniel J. and others},
  title   = {The dynamic geophysical environment of (101955) {B}ennu based on {OSIRIS-REx} measurements},
  journal = {Nature Astronomy},
  volume  = {3},
  pages   = {352--361},
  year    = {2019}
}

@book{scheeres2012,
  author    = {Scheeres, Daniel J.},
  title     = {Orbital Motion in Strongly Perturbed Environments: Applications to Asteroid, Comet and Planetary Satellite Orbiters},
  publisher = {Springer},
  year      = {2012}
}

@article{lauretta2022,
  author  = {Lauretta, Dante S. and others},
  title   = {Spacecraft sample collection and subsurface excavation of asteroid (101955) {B}ennu},
  journal = {Science},
  volume  = {377},
  number  = {6603},
  pages   = {285--291},
  year    = {2022}
}

@article{walsh2022,
  author  = {Walsh, Kevin J. and others},
  title   = {Near-zero cohesion and loose packing of {B}ennu's near subsurface revealed by spacecraft contact},
  journal = {Science Advances},
  volume  = {8},
  pages   = {eabm6229},
  year    = {2022}
}

@book{beletsky1993,
  author    = {Beletsky, Vladimir V. and Levin, Evgenii M.},
  title     = {Dynamics of Space Tether Systems},
  series    = {Advances in the Astronautical Sciences},
  volume    = {83},
  publisher = {Univelt / American Astronautical Society},
  year      = {1993}
}

@article{gascheau1843,
  author  = {Gascheau, Gabriel},
  title   = {Examen d'une classe d'{\'e}quations diff{\'e}rentielles et application {\`a} un cas particulier du probl{\`e}me des trois corps},
  journal = {Comptes Rendus de l'Acad{\'e}mie des Sciences},
  volume  = {16},
  pages   = {393--394},
  year    = {1843}
}

@article{routh1875,
  author  = {Routh, Edward J.},
  title   = {On {L}aplace's three particles, with a supplement on the stability of steady motion},
  journal = {Proceedings of the London Mathematical Society},
  volume  = {6},
  pages   = {86--97},
  year    = {1875}
}

@book{szebehely1967,
  author    = {Szebehely, Victor},
  title     = {Theory of Orbits: The Restricted Problem of Three Bodies},
  publisher = {Academic Press},
  year      = {1967}
}

@article{yoshida1990,
  author  = {Yoshida, Haruo},
  title   = {Construction of higher order symplectic integrators},
  journal = {Physics Letters A},
  volume  = {150},
  number  = {5--7},
  pages   = {262--268},
  year    = {1990}
}

@article{chenciner2000,
  author  = {Chenciner, Alain and Montgomery, Richard},
  title   = {A remarkable periodic solution of the three-body problem in the case of equal masses},
  journal = {Annals of Mathematics},
  volume  = {152},
  number  = {3},
  pages   = {881--901},
  year    = {2000}
}

@article{farquhar1973,
  author  = {Farquhar, Robert W. and Kamel, Ahmed A.},
  title   = {Quasi-periodic orbits about the translunar libration point},
  journal = {Celestial Mechanics},
  volume  = {7},
  pages   = {458--473},
  year    = {1973}
}

@article{richardson1980,
  author  = {Richardson, David L.},
  title   = {Analytic construction of periodic orbits about the collinear points},
  journal = {Celestial Mechanics},
  volume  = {22},
  pages   = {241--253},
  year    = {1980}
}

@article{howell1984,
  author  = {Howell, Kathleen C.},
  title   = {Three-dimensional, periodic, `halo' orbits},
  journal = {Celestial Mechanics},
  volume  = {32},
  pages   = {53--71},
  year    = {1984}
}

@article{broucke1969,
  author  = {Broucke, Roger},
  title   = {Stability of periodic orbits in the elliptic, restricted three-body problem},
  journal = {AIAA Journal},
  volume  = {7},
  pages   = {1003--1009},
  year    = {1969}
}

@book{koon2011,
  author    = {Koon, Wang Sang and Lo, Martin W. and Marsden, Jerrold E. and Ross, Shane D.},
  title     = {Dynamical Systems, the Three-Body Problem and Space Mission Design},
  publisher = {Marsden Books},
  year      = {2011}
}

@article{gomez1998,
  author  = {G{\'o}mez, Gerard and Howell, Kathleen C. and Masdemont, Josep and Sim{\'o}, Carles},
  title   = {Station-keeping strategies for translunar libration point orbits},
  journal = {Advances in the Astronautical Sciences},
  volume  = {99},
  pages   = {949--967},
  year    = {1998}
}

@article{guo2013,
  author  = {Guo, Yanning and Hawkins, Matt and Wie, Bong},
  title   = {Applications of generalized zero-effort-miss/zero-effort-velocity feedback guidance algorithm},
  journal = {Journal of Guidance, Control, and Dynamics},
  volume  = {36},
  pages   = {810--820},
  year    = {2013}
}

@book{moore1966,
  author    = {Moore, Ramon E.},
  title     = {Interval Analysis},
  publisher = {Prentice-Hall},
  year      = {1966}
}

@article{krawczyk1969,
  author  = {Krawczyk, Rudolf},
  title   = {Newton-{A}lgorithmen zur {B}estimmung von {N}ullstellen mit {F}ehlerschranken},
  journal = {Computing},
  volume  = {4},
  pages   = {187--201},
  year    = {1969}
}

@article{makino2003,
  author  = {Makino, Kyoko and Berz, Martin},
  title   = {Taylor models and other validated functional inclusion methods},
  journal = {International Journal of Pure and Applied Mathematics},
  volume  = {4},
  number  = {4},
  pages   = {379--456},
  year    = {2003}
}

@article{daly2023,
  author  = {Daly, R. Terik and others},
  title   = {Successful kinetic impact into an asteroid for planetary defence},
  journal = {Nature},
  volume  = {616},
  pages   = {443--447},
  year    = {2023}
}

@article{thomas2023,
  author  = {Thomas, Cristina A. and others},
  title   = {Orbital period change of {D}imorphos due to the {DART} kinetic impact},
  journal = {Nature},
  volume  = {616},
  pages   = {448--451},
  year    = {2023}
}

@article{cheng2023,
  author  = {Cheng, Andrew F. and others},
  title   = {Momentum transfer from the {DART} mission kinetic impact on asteroid {D}imorphos},
  journal = {Nature},
  volume  = {616},
  pages   = {457--460},
  year    = {2023}
}

@article{michel2022,
  author  = {Michel, Patrick and others},
  title   = {The {ESA} {H}era mission: detailed characterization of the {DART} impact outcome and of the binary asteroid (65803) {D}idymos},
  journal = {The Planetary Science Journal},
  volume  = {3},
  number  = {7},
  pages   = {160},
  year    = {2022}
}

@article{chabot2024,
  author  = {Chabot, Nancy L. and others},
  title   = {Achievement of the {D}ouble {A}steroid {R}edirection {T}est ({DART}) mission objectives},
  journal = {The Planetary Science Journal},
  volume  = {5},
  number  = {2},
  pages   = {49},
  year    = {2024}
}

@article{lauretta2024,
  author  = {Lauretta, Dante S. and others},
  title   = {Asteroid (101955) {B}ennu in the laboratory: properties of the sample collected by {OSIRIS-REx}},
  journal = {Meteoritics \& Planetary Science},
  volume  = {59},
  pages   = {2453--2486},
  year    = {2024}
}

@article{mccoy2025,
  author  = {McCoy, Timothy J. and others},
  title   = {An evaporite sequence from ancient brine recorded in {B}ennu samples},
  journal = {Nature},
  volume  = {637},
  pages   = {1072--1077},
  year    = {2025}
}

@article{glavin2025,
  author  = {Glavin, Daniel P. and others},
  title   = {Abundant ammonia and nitrogen-rich soluble organic matter in samples from asteroid (101955) {B}ennu},
  journal = {Nature Astronomy},
  volume  = {9},
  pages   = {199--210},
  year    = {2025}
}

@article{richardson2024,
  author  = {Richardson, Derek C. and Agrusa, Harrison F. and Barbee, Brent and others},
  title   = {The dynamical state of the {D}idymos system before and after the {DART} impact},
  journal = {The Planetary Science Journal},
  volume  = {5},
  number  = {8},
  pages   = {182},
  year    = {2024}
}

@article{sunshine2026,
  author  = {Sunshine, Jessica M. and Rizos, Juan L. and Barnouin, Olivier S. and Daly, R. Terik and others},
  title   = {Evidence of recent material transport within a binary asteroid system},
  journal = {The Planetary Science Journal},
  volume  = {7},
  number  = {3},
  pages   = {56},
  year    = {2026}
}

@misc{gramigna2026,
  author       = {Gramigna, Edoardo and Lasagni Manghi, Riccardo and Zannoni, Marco and Tortora, Paolo and Gaitanas, Michalis and Gkolias, Ioannis and others},
  title        = {Hera orbit determination covariance analysis of {D}idymos binary asteroid with the full two-body problem},
  howpublished = {arXiv:2610.14784},
  year         = {2026}
}

@article{shirobokov2017,
  author  = {Shirobokov, Maksim and Trofimov, Sergey and Ovchinnikov, Mikhail},
  title   = {Survey of station-keeping techniques for libration point orbits},
  journal = {Journal of Guidance, Control, and Dynamics},
  volume  = {40},
  number  = {5},
  pages   = {1085--1105},
  year    = {2017}
}

@article{lujan2022,
  author  = {Lujan, David and Scheeres, Daniel J.},
  title   = {Earth--{M}oon {$L_2$} quasi-halo orbit family: characteristics and manifold applications},
  journal = {Journal of Guidance, Control, and Dynamics},
  volume  = {45},
  number  = {11},
  pages   = {2000--2013},
  year    = {2022}
}

@article{elobaid2022,
  author  = {Elobaid, Mohamed and Mattioni, Mattia and Monaco, Salvatore and Normand-Cyrot, Doroth{\'e}e},
  title   = {Station-keeping of {$L_2$} halo orbits under sampled-data model predictive control},
  journal = {Journal of Guidance, Control, and Dynamics},
  volume  = {45},
  number  = {9},
  pages   = {1738--1747},
  year    = {2022}
}

@inproceedings{sanaga2024,
  author    = {Sanaga, Rohith Reddy and Howell, Kathleen C.},
  title     = {Analyzing the challenging region in the {E}arth--{M}oon {$L_2$} halo family via {H}ill restricted four-body problem dynamics},
  booktitle = {AIAA SCITECH 2024 Forum},
  year      = {2024}
}

@article{wang2026,
  author  = {Wang, Qian and Jiang, Chong and Li, Shunli},
  title   = {Robust model predictive control for autonomous spacecraft close-proximity operations around an asteroid},
  journal = {Aerospace},
  volume  = {13},
  number  = {6},
  pages   = {523},
  year    = {2026}
}

@article{nolan2013,
  author  = {Nolan, Michael C. and Magri, Christopher and Howell, Ellen S. and Benner, Lance A. M. and Giorgini, Jon D. and Hergenrother, Carl W. and Hudson, R. Scott and Lauretta, Dante S. and Margot, Jean-Luc and Ostro, Steven J. and Scheeres, Daniel J.},
  title   = {Shape model and surface properties of the {OSIRIS-REx} target asteroid (101955) {B}ennu from radar and lightcurve observations},
  journal = {Icarus},
  volume  = {226},
  number  = {1},
  pages   = {629--640},
  year    = {2013},
  doi     = {10.1016/j.icarus.2013.05.028}
}

@article{scheeres2016,
  author  = {Scheeres, Daniel J. and Hesar, Saeid G. and Tardivel, Simon and Hirabayashi, Masatoshi and Farnocchia, Davide and McMahon, Jay W. and Chesley, Steven R. and Barnouin, Olivier and Binzel, Richard P. and Bottke, William F. and Daly, Michael G. and Emery, Joshua P. and Hergenrother, Carl W. and Lauretta, Dante S. and Marshall, John R. and Michel, Patrick and Nolan, Michael C. and Walsh, Kevin J.},
  title   = {The geophysical environment of {B}ennu},
  journal = {Icarus},
  volume  = {276},
  pages   = {116--140},
  year    = {2016},
  doi     = {10.1016/j.icarus.2016.04.013}
}

@article{scheeres2020,
  author  = {Scheeres, Daniel J. and French, Andrew S. and Tricarico, Pasquale and Chesley, Steven R. and Takahashi, Yu and Farnocchia, Davide and McMahon, Jay W. and Brack, Daniel N. and Davis, Alex B. and Ballouz, Ronald-Louis and Jawin, Erica R. and Rozitis, Benjamin and Emery, Joshua P. and Ryan, Andrew J. and Park, Ryan S. and Rush, Brian P. and Mastrodemos, Nickolaos and Kennedy, Brian M. and Bellerose, Julie and Lubey, Daniel P. and Velez, Dianna and Vaughn, A. T. and Leonard, Jason M. and Geeraert, Jeroen and Page, Bryan and Antreasian, Peter and Getzandanner, Kenneth and Rowlands, David and Mazarico, Erwan M. and Small, Joseph and Highsmith, Dolan E. and Moreau, Michael and Bos, Brent J. and Rizk, Bashar and Bierhaus, Edward B. and Walsh, Kevin J. and Barnouin, Olivier S. and Daly, Michael G. and Seabrook, Jeffrey A. and Al Asad, Manar M. and Philpott, Lydia C. and Johnson, Catherine L. and Hartzell, Christine M. and Hamilton, Victoria E. and Michel, Patrick and Lauretta, Dante S.},
  title   = {Heterogeneous mass distribution of the rubble-pile asteroid (101955) {B}ennu},
  journal = {Science Advances},
  volume  = {6},
  number  = {41},
  pages   = {eabc3350},
  year    = {2020},
  doi     = {10.1126/sciadv.abc3350}
}

@book{poncelet1829,
  author    = {Poncelet, Jean-Victor},
  title     = {Cours de M{\'e}canique Industrielle},
  publisher = {Mme Thiel},
  address   = {Metz},
  year      = {1829}
}

@article{katsuragi2007,
  author  = {Katsuragi, Hiroaki and Durian, Douglas J.},
  title   = {Unified force law for granular impact cratering},
  journal = {Nature Physics},
  volume  = {3},
  number  = {6},
  pages   = {420--423},
  year    = {2007},
  doi     = {10.1038/nphys583}
}

@article{clark2013,
  author  = {Clark, Abram H. and Behringer, Robert P.},
  title   = {Granular impact model as an energy-depth relation},
  journal = {EPL (Europhysics Letters)},
  volume  = {101},
  number  = {6},
  pages   = {64001},
  year    = {2013},
  doi     = {10.1209/0295-5075/101/64001}
}
\end{document}